\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,fancyhdr,xcolor}
\usepackage{hyperref}
\definecolor{ink}{RGB}{24,52,78}
\definecolor{sea}{RGB}{0,90,93}
\hypersetup{colorlinks=true,linkcolor=sea,urlcolor=sea,citecolor=sea,
 pdftitle={Local invariants and primitive cycles in positive characteristic},
 pdfauthor={Sihan Chen},
 pdfsubject={The cohomological Hodge standard conjecture in positive characteristic}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{condition}[theorem]{Condition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\PP}{\mathbf P}
\newcommand{\A}{\mathcal A}
\newcommand{\OO}{\mathcal O}
\newcommand{\T}{\mathcal T}
\newcommand{\Sx}{\mathcal S}
\newcommand{\W}{\mathcal W}
\newcommand{\Y}{\mathcal Y}

\newcommand{\F}{\mathbf F}
\newcommand{\C}{\mathbf C}
\newcommand{\Ra}{\mathbf R}
\newcommand{\ol}{\overline}
\newcommand{\GG}{\mathcal G}

\newcommand{\calP}{\mathcal P}

\newcommand{\im}{\operatorname{im}}
\newcommand{\spc}{\operatorname{sp}}
\newcommand{\fib}{\operatorname{fib}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\res}{\operatorname{res}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Bl}{\operatorname{Bl}}
\newcommand{\CH}{\operatorname{CH}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\rk}{\operatorname{rk}}

\newcommand{\st}{\mathrm{sh}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\ATC}[1]{\href{https://github.com/openai/math/blob/a2bbc6fd79ca59f967fa6599169d1e688ca75185/preprints/The-arithmetic-tensor-curve-December-30-2026/#1/paper.pdf}{Paper #1}}

\usepackage{needspace}
\usepackage{enumitem}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=*}
\newcommand{\Fr}{\operatorname{Fr}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\WD}{\mathrm{WD}}
\newcommand{\RR}{\mathcal R}
\newcommand{\Frob}{\Phi}
\newcommand{\linkhx}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\linkar}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\bibliohead}{\phantomsection\addcontentsline{toc}{section}{References}}
\numberwithin{equation}{section}
\begin{document}
\thispagestyle{plain}
\noindent{\sffamily\small\bfseries\color{sea} ARITHMETIC GEOMETRY \hfill 1 JANUARY 2027}
\par\vspace{12pt}\noindent
{\LARGE\bfseries\color{ink}Local invariants and primitive cycles\\[4pt] in positive characteristic\par}
\vspace{7pt}
\noindent{\large\itshape The Hodge standard conjecture for rational cycle classes\par}
\vspace{7pt}\noindent{\large\bfseries Sihan Chen}\quad{\small\href{mailto:3565586261@qq.com}{\texttt{3565586261@qq.com}}}\par
\vspace{12pt}
\noindent\textbf{Abstract.}
We prove the cohomological Hodge standard conjecture for smooth projective varieties over algebraically closed fields of characteristic $p>0$, with primitivity of rational cycle classes tested in $\ell$-adic cohomology for $\ell\ne p$. The proof uses the comparison theorems of OpenAI's arithmetic tensor curve series.

For a smooth projective variety of even dimension over a finite field, we embed its primitive middle cohomology isometrically into the inertia invariants of a smooth complete intersection over a number field. A second modification and two horizontal divisors recover the orthogonal hyperplane of a prescribed primitive cycle from a map on local invariants of relative cohomology. Neither the variety nor the cycle has to lift.

We realize the diagram by ordinary pairs and identify the rational structures supplied by the mixed and pure local comparisons. In the latter comparison, scalar conjugation on the rational columns corresponds to Betti conjugation followed by the Weil operator. We establish this identity on finite restrictions before cancelling the auxiliary factors. The Hodge--Riemann relations then give a positive rational form. Orthogonal projection of a global class recovers the signed intersection number at a single coefficient prime.
\smallskip



\begingroup\small\setlength{\parskip}{0.5pt}
\renewcommand{\contentsname}{Contents}
\tableofcontents
\endgroup
\clearpage

\section{Primitive cycles and the local images}

Let $p$ be a prime. We work with rational $\ell$-adic cohomology for $\ell\ne p$. On a smooth projective $d$-fold $X$ write $h$ for an ample divisor class and $P^i(X)$ for the kernel of $h^{d-i+1}$ on $H^i(X)$, $i\le d$. Tate twists will be displayed on fixed spaces and on maps where the normalization matters. In geometric calculations with one coefficient prime we often suppress a common twist.

Unless otherwise indicated the ground field for a cohomology group is algebraically closed and the coefficients are $\Q_\ell$. We use geometric Frobenius. It acts by $q^{-1}$ on $\Q_\ell(1)$ for a residue field with $q$ elements. We allow positive rational multiples of ample line bundles. We use the same symbol for a linear map and its Tate twists.

The cohomological form of the Hodge standard conjecture considered here predicts the following implication for $z\in\CH^r(X)_{\Q}$ and $2r\le d$.
\[
 0\ne\cl_\ell(z)\in P^{2r}(X)(r)
 \quad\Longrightarrow\quad (-1)^r\deg(z^2 h^{d-2r})>0.
\]

The question concerns the image of the cycle map with rational coefficients. Primitivity is tested in cohomology. The obstacle is that a comparison of dimensions does not control the sign of an intersection number. We associate two spaces to one cycle. For a nonzero primitive class, their difference will be a line on which the value of the pairing is known up to a square. See \cite{Groth,Kleiman} for the standard conjectures and \cite{Segre} for a criterion concerning the algebraicity of the inverse Lefschetz operation. In the complex setting of \cite[Theorem~1.1]{Wang} the standard sign conjecture $C^+$ concerns the even projector. Here the question is the sign of a quadratic form.

\subsection{A diagram over a number field}

The first modification will produce $S$ and a space of pairs of primitive classes with the same restriction to the intersection of the two components. The second will cut out the subspace annihilated by a given cycle, using a relative cohomology group. We first describe the diagram of generic fibres. For a number field $K$ and a finite place $v$ above $p$, let $G_v$ and $I_v$ denote the decomposition group and inertia group at a fixed prolongation. Let $C(Y)$ be cochains of the geometric generic fibre of a proper model $\Y$, with their Galois action. We retain the diagram, including all commutative squares, before passing to cohomology. Define
\begin{align}
 B&=\fib\big(C(T)\oplus C(A)\longrightarrow C(W_+)\oplus C(W_-)\big),\nonumber\\
 K_A&=\fib\big(C(S)\to C(A)\big),\qquad
 K_B=\fib\big(C(S)\to B\big).\label{eq:diagram}
\end{align}
The first arrow is the difference of the two restrictions to each $W_\pm$. The two compositions to $S$ agree on each $W_\pm$. These equalities give the arrow to $B$, and projection gives $K_B\to K_A$. The fibre is the homotopy fibre, or the shifted cone taken on this diagram. We impose no equality between the union of $W_+$ and $W_-$ and a scheme-theoretic intersection.

Here $S,A,T,W_\pm$ are smooth projective schemes over $K$. Their dimensions are $2m,2m-1,m,m-1$, respectively. The maps in the diagram are closed immersions on generic fibres. To interpret the fibres one can use functorial cochains and totalize the finite diagram. In particular all null homotopies come from the specified commuting squares. Section~\ref{sec:inputs} gives an alternative description by ordinary algebraic pairs.

\begin{theorem}[Geometric reduction]\label{thm:geom}
Let $X/\ol{\F}_p$ be smooth, projective and connected of dimension $n=2m>0$, and let $h$ be ample. For any $z\in\CH^m(X)_\Q$ one can choose a number field $K$, a place $v\mid p$ and a diagram \eqref{eq:diagram}, after descent to a finite field of definition. The construction works for every $\ell\ne p$. The generic fibre $S$ is a smooth complete intersection in the ambient projective bundle of Lemma~\ref{lem:ambient}. It has dimension $n$, polarization $L$ and $H^{n-1}(S)=0$. Its model is strictly semistable at $v$. There is a Frobenius-equivariant isometric injection
\[
 \nu_\ell:P^n(X)\longrightarrow P^n(S)^{I_v}.
\]
Put
\[
 J_{Y,\ell}=\im\big(H^n(K_Y)(m)^{G_v}\longrightarrow
                      H^n(S)(m)^{G_v}\big),\qquad Y=A,B .
\]
The residue field is chosen so that $X,h,z$ are defined over it. In fact $J_{A,\ell}=P^n(S)(m)^{G_v}$. For each $\ell$ for which $z_\ell=\cl_\ell(z)$ is primitive, one has
\begin{equation}\label{eq:hyperplane}
 v_{z,\ell}=\nu_\ell(z_\ell)\in J_{A,\ell},
 \qquad J_{B,\ell}=J_{A,\ell}\cap v_{z,\ell}^{\perp}.
\end{equation}
The pairing is cup product followed by the trace. For an arbitrary $z$ one still has the test
\begin{equation}\label{eq:inertiatest}
 z_\ell=0\quad\Longleftrightarrow\quad
 \dim J^{\rm in}_{A,\ell}=\dim J^{\rm in}_{B,\ell}.
\end{equation}
More precisely, with subscripts for generalized eigenspaces of a given weight,
\[
 J^{\rm in}_{Y,\ell}=
 \left(\im\left(H^n(K_Y)^{I_v}\longrightarrow
                          H^n(S)^{I_v}\right)\right)_{(n)}.
\]
There is no Tate twist in this last definition. The two dimensions in \eqref{eq:inertiatest} differ by at most one.

For a finite list of cycles on the same polarized $X$, one may keep $K,v,S,L,\nu_\ell$ and the subspace $J_{A,\ell}$ fixed. The auxiliary varieties and the smaller images may vary.
\end{theorem}

\subsection{What is needed for a sign}
Write $q_\ell(x,y)=(-1)^m\int_Sxy$ on $P^n(S)(m)$. We call the class of the determinant of a Gram matrix the discriminant and use no dimension-dependent sign. The zero space has discriminant $1$.

\begin{condition}[Local determinants]\label{cond:det}
For every $(X,h,z)$ as in Theorem~\ref{thm:geom}, one can make the choices in Sections~\ref{sec:ambient}--\ref{sec:read} so that the following statements hold for both $Y=A,B$. The dimension of $J_{Y,\ell}$ is independent of $\ell\ne p$. The restriction of $q_\ell$ to this image is nondegenerate. There is a number $d_Y\in\Q_{>0}$, depending on the diagram, such that
\[
          \disc(q_\ell|J_{Y,\ell})=[d_Y]\quad
                     \text{in }\Q_\ell^\times/\Q_\ell^{\times2}
                     \qquad(\ell\ne p).
\]
\end{condition}
For each diagram a sufficient condition is a rational inclusion $J_B\subset J_A$ and a positive definite rational form on $J_A$ inducing the two spaces and their forms over $\Q_\ell$ itself. A common positive rational multiplier can be absorbed in the rational form. Condition~\ref{cond:det} itself requires no simultaneous choice of bases or rational embedding of the two spaces.

\begin{theorem}[Cohomological Hodge standard conjecture]\label{thm:sign}
Let $X$ be a smooth projective $d$-fold over an algebraically closed field of characteristic $p>0$, let $h$ be an ample divisor class and let $\ell\ne p$. For $z\in\CH^r(X)_\Q$ with $2r\le d$,
\[
  0\ne\cl_\ell(z)\in P^{2r}(X)(r)
       \quad\Longrightarrow\quad (-1)^r\deg(z^2 h^{d-2r})>0.
\]
\end{theorem}

Section~\ref{sec:sign} reduces Theorem~\ref{thm:sign} to Condition~\ref{cond:det}. Proposition~\ref{prop:sign} proves the condition using the rational comparison in Section~\ref{sec:inputs} and the real structure in Lemma~\ref{lem:conj}.

The reduction first uses nondegeneracy on $J_{A,\ell}$ to make the test \eqref{eq:inertiatest} work on decomposition-group invariants. This works even for cycles that are not known to be primitive. For a nonzero primitive class, the square class of the signed intersection number is then $[d_A/d_B]$ at every coefficient prime. Section~\ref{sec:sign} also gives a different sufficient condition. With an extra projective space in the ambient variety, we extend the specified cycle to a primitive ambient class. Its restriction to $S$ differs from the embedded vector by an element of $J_{B,\ell}$. Under the nondegeneracy required for orthogonal projection this fixes the scale of the vector. Proposition~\ref{prop:oneprime} tests the sign at one prime, and Lemma~\ref{lem:scale} normalizes the functionals even for nonprimitive classes. Applying that calculation to products with projective spaces separates the pairings of the individual primitive components in Proposition~\ref{prop:triangular}.

\subsection{Related results and the scope of the reduction}
Milne proves positivity for a good theory of rational Tate classes and deduces the sign for algebraic classes when they belong to that theory \cite[Theorem~3.9 and Corollary~3.12]{MilneRTC}. See also \cite[Theorem~9.3 and Aside~9.4]{Milne}. This involves additional information beyond a dimension count of Frobenius invariants. For abelian fourfolds and for powers under dimension or Frobenius rank hypotheses see \cite{Ancona,Agugliaro}. For the pairing of specialized Hodge classes with products of divisors in good reduction see \cite[Theorem~1.1]{MilneOA}. Milne \cite{MilneAb} reduces the Hodge standard conjecture for abelian varieties to the Hodge conjecture for CM abelian varieties. The preprint \cite[Corollary~8.4]{CM} applies this reduction. See also the expositions of the rationality and CM results in \cite{Mad,vHS} and the account in \cite{MilneReport}. For K3 squares and powers of certain K3 surfaces see \cite{IIK}. For an explicit study of the primitive lattice on even-dimensional Hermitian varieties see \cite{Harashita}, and for special families of fourfolds see \cite{Alien}. P\'al \cite{Pal} studies the Grothendieck--Witt class of the full middle pairing over $\Q_\ell$. A class of the whole form does not by itself specify the value on a given rational cycle.

A general sign assertion is also stated in \cite[Theorem~49.1]{DeC}. Its proof uses injectivity of an automorphic transfer. The argument in \cite[Theorem~43.2]{DeC} invokes positivity for nonzero transfer vectors, which by itself leaves open whether a nonzero input has zero transfer. In our setting nonvanishing is detected by the matching calculation \eqref{eq:injfunctional} and the fixed-vector test of Lemma~\ref{lem:fixed}.

Henriksson \cite[\S3, in particular (6)]{Hen} passes from an affine lifting and two compactifications to a Frobenius-equivariant subquotient of inertia invariants. That work includes the reduction of the semisimplicity question to local monodromy. Here a choice of normal bundle gives an isometric injection and a unique pair of primitive representatives. The dependence on a specified cycle enters through a second modification.

Long \cite[Theorems~1--3 and \S7.2]{Long} uses local monodromy and two affine slices to recover special-fibre cycle classes for a smooth projective lifting. His Theorem~3(1), conditional on his realization and local map assumptions, compares relations and ranks, including the crystalline realization. As explained in his \S7.2, the results on special maps, rigid arrows and nearby arrows in \cite[Proposition~53.2 and Theorems~53.7 and 53.9]{ATC28} already give a route to such consequences. The nearby-arrow statement there uses endpoints coming from algebraic motives in characteristic zero. Our two horizontal divisors differ on the model by one vertical component. Their purpose is to recover a kernel for an arbitrary $X$, including when a smooth projective lifting is unavailable. Our argument only treats $\ell\ne p$. We use the special fibre to construct this kernel, and take the arithmetic inputs on pairs over a number field.

The proof of Theorem~\ref{thm:geom} ends in Section~\ref{sec:read}. We use the arithmetic tensor curve results of OpenAI \cite{ATC1,ATC13,ATC16a,ATC29} in the comparison in Sections~\ref{sec:inputs}--\ref{sec:real}. In particular, neither a general Tate conjecture nor a prior independence theorem for algebraic cycle classes is used in the reduction.

\section{The first modification}\label{sec:ambient}

\subsection{A normal bundle with trivial Chern classes}
Replace $h$ by a positive multiple so that it is very ample. This preserves primitivity. Our convention for a projective bundle is that it parametrizes lines, with tautological dual of class $\xi$.

\begin{lemma}\label{lem:ambient}
There is an embedding $X\hookrightarrow P$ into the special fibre of a smooth projective scheme defined over $\Z$, with a very ample class $H$ defined on the ambient family, such that
\[
  H|_X=s h,\quad s>0,\qquad
  [N_{X/P}]=c[\OO_X]\ \text{in }K_0(X),\qquad c>n+2.
\]
The geometric generic fibre and all geometric special fibres of the ambient family have vanishing odd cohomology.
\end{lemma}

\begin{proof}
Here $T$ denotes the relative tangent bundle on an ambient scheme over $\Z$ and the ordinary tangent bundle on $X$. Choose $k$ large enough that $T_X(kh)$ and $\Omega_X^1(kh)$ are globally generated. Take the graph of their classifying maps together with the given embedding into projective space. This embeds $X$ in
\[
 P_0=\PP^a\times\Gr_1\times\Gr_2.
\]
Let $Q_i$ denote the universal quotient bundles, and put $B_0=Q_1\otimes\OO_{\PP^a}(-k)$. Its restriction is $T_X$. The product polarization $H_0$ from $\OO(1)$ and the two determinants restricts to $(1+2nk)h$ as the canonical classes cancel. On $P_0$ choose a surjection $\OO^c\to T_{P_0}$ from the infinitesimal general linear actions, with kernel $G$. These constructions on the ambient variety are defined over $\Z$. Surjectivity in every characteristic follows by extending a map from a subspace to its quotient to an endomorphism of the whole space. Add enough zero columns to arrange the bound on $c$. The two Grassmannians parametrize quotients of free modules, so that no lift of either bundle on $X$ is needed.

Embed $P_0$ by the trivial summand in $P=\PP_{P_0}(\OO\oplus G\oplus B_0)$. The section has normal bundle $G\oplus B_0$. The tangent sequence on $X$ now gives
\[
 [N_{X/P}]=[T_{P_0}|_X]-[T_X]+[G|_X]+[B_0|_X]=c[\OO_X].
\]
Take $H$ from the tautological dual tensored by a large power of $H_0$. The projective bundle formula and the Schubert cells give the vanishing.
\end{proof}

\subsection{The branches}
All the special-fibre data are defined over a finite extension of $\F_p$. Work over the local ring $O$ of a number field at a place with this residue field and uniformizer $\pi$. Such an unramified place can be obtained by lifting a monic irreducible polynomial over $\F_p$. We allow finite extensions of the residue field in our choices. An extension can be realized by the same procedure, unramified at the working place, so regular semistable equations are preserved.

Write $\calP$ for the ambient scheme over $O$ and blow it up in $X$ supported in the closed fibre. In local parameters the ideal is generated by $\pi$ and $c$ independent normal coordinates. The two components of the special fibre and their intersection are
\begin{equation}\label{eq:branches}
 U=\PP(N_{X/\calP}),\qquad V=\Bl_XP,\qquad
 J=\PP(N_{X/P}).
\end{equation}
The total space is regular and the branches have multiplicity one. On $U$, $J$ is the hyperplane from the quotient $N_{X/\calP}\to\OO_X$. On $V$ it is the exceptional divisor.

In particular the normal sequence
\[
 0\longrightarrow N_{X/P}\longrightarrow N_{X/\calP}
       \longrightarrow\OO_X\longrightarrow0
\]
need not split. Only its quotient and its class in $K_0$ are used. The blowup is locally described on a normal chart by $\pi=t u$, with $t$ the exceptional parameter, and on the $\pi$-chart by a smooth chart over $O$.

Use additive notation for divisor classes. For $d$ sufficiently large, cut by $c$ general sections of $L=dH-U$ on the blowup. This line bundle is relatively very ample for $d$ large. Indeed, generators of the twisted ideal of $X$ embed the blowup into a product with a projective space, and a further ample twist gives the Segre embedding. We take sections coming from the twisted ideal on $\calP$, so that the hyperplanes and the model are defined over the same trait. Their reductions give the base point free system with this embedding, including normal directions. The resulting systems embed each smooth stratum. In particular vanishing of a section and of its first derivatives on a stratum of dimension $b$ imposes $b+1$ independent linear conditions, also in characteristic $p$. Successive Bertini on the components and their intersection gives a regular strictly semistable model $\Sx$ with two smooth components $D,E$ meeting along $F$, the respective sections of $U,V,J$. Each of $D,E,F$ is geometrically connected by weak Lefschetz, since their dimensions are $n,n,n-1$. We use weak Lefschetz for smooth ample cuts throughout. Indeed the complement in a smooth projective $b$-fold is smooth affine and its compactly supported cohomology vanishes below degree $b$ by duality and affine vanishing \cite[Theorem~15.1]{LEC}. Localization gives the restriction isomorphism in degrees below $b-1$ and injectivity in degree $b-1$. All choices can be lifted to $O$ after a residue field extension. A full lattice of possible lifts with the prescribed reductions is Zariski dense in the generic coefficient space. The generic fibre $S$ is a smooth complete intersection in the original ambient variety. We use this same choice procedure below. Compare \cite{JS} for the discrete valuation setting.

The morphism $b:D\to X$ is proper of degree one. Over the generic point of $X$, $c$ independent linear forms cut one reduced point in $\PP^c$. Independence is a nonempty open condition, since the chosen systems span the conormal fibre at any preassigned geometric point of $X$. On $U$ we have $L=ds h+\xi$ and $[J]=\xi$, with pullbacks understood. On $V$ the formula is $L=dH-J$. In particular
\begin{equation}\label{eq:low}
 H^i(D)\xrightarrow{\sim}H^i(F)\quad (i\le n-2).
\end{equation}
Indeed these groups come from $U$ and $J$ by weak Lefschetz, and restriction between the two projective bundles is an isomorphism in this range. This argument does not require the divisor $F$ on $D$ to be ample. The class $L_F=L|_F$ is ample. Weak Lefschetz on the generic fibre gives $H^{n-1}(S)=0$.

\begin{lemma}\label{lem:primitive}
For any $x\in P^n(X)$, $b^*x$ restricts to zero on $F$ and belongs to $P^n(D)$ for the class $L$. The pair $(b^*x,0)$ is a matching pair on the special fibre.
\end{lemma}
\begin{proof}
Every class of degree $n-2$ on $F$ is a sum of restrictions of $\xi^a y$ on $J$, where $y$ comes from $X$. Pairing with the restriction in question gives
\[
 \int_J x\,\xi^a y\,(\xi+ds h)^c =\int_J x\,y\,\xi^{a+c}=0.
\]
The first equality uses $hx=0$. The second uses $\xi^c=0$ on $J$, by Lemma~\ref{lem:ambient} and the projective bundle relation. Duality proves the first assertion. This also explains the role of the normal bundle. Without its Chern class constraint the reduction of $\xi^c$ could give additional terms. On $D$ one has $\xi=[F]$, so the projection formula gives $L b^*x=0$.
\end{proof}

\subsection{Matching without a primitivity assumption on the prescribed cycle}
Write $j_D:F\hookrightarrow D$, $j_E:F\hookrightarrow E$. Let $P_D$ and $P_E$ be the primitive middle spaces for $L$.

\begin{lemma}\label{lem:matching}
Every $a\in P_D$ can be matched with an $a'\in P_E$, so $j_D^*a=j_E^*a'$. The map
\[
 b^*:H^n(X)\longrightarrow H^n(D)/LH^{n-2}(D)
\]
is injective.
\end{lemma}
\begin{proof}
The orthogonal complement of $P_E$ in $H^n(E)$ is $LH^{n-2}(E)$ by hard Lefschetz \cite[Th\'eor\`eme~4.1.1]{Weil}. For the first assertion, the annihilator of $j_E^*P_E$ in $H^{n-2}(F)$ is the kernel of
\[
 j_{E*}:H^{n-2}(F)\longrightarrow H^n(E)/LH^{n-2}(E),
\]
with the usual Gysin twist. This kernel is $LH^{n-4}(F)$. Here negative degrees mean zero. Restriction $H^{n-2}(J)\to H^{n-2}(F)$ is an isomorphism. The analogous map $V\to E$ in cohomology is an isomorphism in degree $n-2$ and injective in degree $n$. The Gysin square commutes by transversality. Thus both a proposed relation and its putative Lefschetz preimage can be tested on $V$. For $j:J\to V$ the blowup formula in the relevant range gives
\[
 H^i(V)=H^i(P)\oplus j_*H^{i-2}(J)(-1),\qquad i=n-2,n .
\]
For clarity, the exact sequence of the blowup square \cite[Tag~0EW3]{Stacks} identifies cohomology on $V$ modulo the ambient summand with that on $J$ modulo pullback from $X$. Indeed the pullback from $P$ splits by proper pushforward of degree one, so the connecting morphisms vanish. One can take the exact sequence first with finite coefficients and then pass to $\Q_\ell$ by finiteness. The nonconstant projective bundle summands on $J$ are supplied by $j_*$ since $j^*j_*$ is multiplication by $-\xi$. There is no highest-power relation in the indicated degrees because $c>n+2$. Thus $j_*$ is injective here. If $j_*u=L(v+j_*w)$, projection onto the ambient summand gives $dHv=0$, since $[J]v=j_*j^*v$ and $Lj_*w=j_*(L|_Jw)$. Hard Lefschetz on $P$ gives $v=0$, hence $u=L|_Jw$. Conversely any such $u$ works. The restriction of $a$ annihilates $LH^{n-4}(F)$ by the projection formula. This proves the matching statement.

For the injection it suffices by weak Lefschetz to work on $U$. In the range in question there is no relation involving the highest occurring power of $\xi$. Comparing the leading power and descending shows that a class pulled back from $X$ which equals $(ds h+\xi)\sum_i \xi^i v_i$ must vanish.
\end{proof}

In particular the map
\begin{equation}\label{eq:injfunctional}
 H^n(X)(m)\longrightarrow
  \big\{(a,a')\in P_D(m)\oplus P_E(m):j_D^*a=j_E^*a'\big\}^{\vee},
 \qquad z\longmapsto\left((a,a')\mapsto\int_D a\,b^*z\right)
\end{equation}
is injective. Indeed every $a$ occurs and the orthogonal complement of $P_D$ is $LH^{n-2}(D)$. This observation will also be used for linear combinations with coefficients in $\Q_\ell$.

\section{Specialization and a unique primitive representative}\label{sec:support}

We use the descriptions of the extreme weight pieces in \cite[(1.1.2)--(1.1.3)]{Zhang}. We recall their proof to specify the maps on the diagram. For the general invariant cycle problem compare \cite[Theorem~1.3.1]{Zhang}. We need only the piece of weight $n$ in degree $n$ of the inertia image, together with a calculation on relative groups that will also control the extra components in a second modification. All special fibres are geometric. We use the actual Galois action, before any semisimplification.

For a proper regular strictly semistable $\Y/O$ let
\[
 U(\Y)=R\Gamma(Y_0),\qquad
 D_!(\Y)=R\Gamma_{Y_0}(\Y^{\st}),\qquad
 \chi(\Y)=R\Gamma(I_v,C(Y)).
\]
The superscript denotes passage to the strict henselization of the trait. Proper base change, localization and descent for the generic point give a functorial triangle
\begin{equation}\label{eq:local}
 D_!(\Y)\longrightarrow U(\Y)\longrightarrow\chi(\Y)\longrightarrow .
\end{equation}

We use these functors on the vertices first and then take the same finite fibres as in \eqref{eq:diagram}. This gives a triangle also for $B$ and $K_Y$. One construction is to use the fibre of restriction from the strict model to its generic fibre for the first term of \eqref{eq:local}. All the pullbacks of pairs then commute, even for a map that is not transverse to the strata. The middle identification is proper base change \cite[Tag~095T]{Stacks} over the strictly henselian trait, where \'etale global sections are computed at the geometric closed point. The last one follows from Hochschild--Serre for its fraction field, whose absolute Galois group is $I_v$. All three retain the action of the residue-field Galois group.

One may calculate with torsion coefficients first and pass to the $\ell$-adic limit. Inertia has $\ell$-cohomological dimension one here. Indeed wild inertia is pro-$p$, and the only surviving pro-$\ell$ part of tame inertia is $\Z_\ell(1)$. Equivalently one can first take invariants under its pro-prime-to-$\ell$ kernel and then use a two-term complex. Thus
\begin{equation}\label{eq:edge}
 0\longrightarrow H^1(I_v,H^{i-1}C)
 \longrightarrow H^i R\Gamma(I_v,C)
 \longrightarrow (H^i C)^{I_v}\longrightarrow0.
\end{equation}
For $C=C(S)$ and $i=n$ the left term vanishes.

Use $(a)$ as a weight subscript for the sum of generalized Frobenius eigenspaces of weight $a$ before a common Tate twist. The eigenvalues arising from the special fibres have this separation by purity. The formation of a specified sum of generalized eigenspaces is exact, by the primary decomposition for one operator. No semisimplicity assertion is implicit in this notation. For equivariant diagrams that have further eigenvalues, one can first work with each of the finitely many eigenvalues in the target over a splitting field.

\begin{lemma}[Support calculation, {\cite[(1.1.2)--(1.1.3)]{Zhang}}]\label{lem:support}
For the components $Y_i$ of $Y_0$ and intersections $Y_J$ there are natural identifications
\begin{align*}
 H^aU(\Y)_{(a)}
  &=\ker\left(\bigoplus_i H^a(Y_i)\longrightarrow
              \bigoplus_{i<j}H^a(Y_{ij})\right),\\
 H^aD_!(\Y)_{(a)}
  &=\operatorname{coker}\left(
   \bigoplus_{i<j}H^{a-4}(Y_{ij})(-2)
     \longrightarrow\bigoplus_i H^{a-2}(Y_i)(-1)\right).
\end{align*}
The arrows are differences of restrictions and signed Gysin maps respectively. All weights of $H^a U$ are at most $a$, and those of $H^a D_!$ are at least $a$. A horizontal cut transverse to every stratum acts by ordinary restriction on these presentations.
\end{lemma}

\begin{proof}
The closed cover resolution for $U$ has terms $\bigoplus_{|J|=r}H^b(Y_J)$ at $(r-1,b)$. The resolution for a union of supports, with absolute purity for the regular immersions of the strata, has terms
\[
 E_1^{1-r,b}=\bigoplus_{|J|=r} H^{b-2r}(Y_J)(-r)\Longrightarrow H^{1-r+b}D_!(\Y).
\]
Both rows have weight $b$ by \cite{Weil}. For $r\ge2$ a differential $d_r$ connects different row weights, so the spectral sequences degenerate at $E_2$. In total degree $a$, the ordinary terms have $b\le a$ and the support terms have $b\ge a$. The weight-$a$ part is therefore unambiguous even in the presence of extensions. The asserted parts are the first column or its quotient. Purity and transverse pullback give the last statement. For purity see \cite{Gabber}. We use the transverse base change and self-intersection formulas for fundamental classes, as in \cite{Fulton,DJK}.
\end{proof}

On a tuple $(\lambda_i)$ in the second presentation the map to the first has component
\begin{equation}\label{eq:matrix}
 -\sum_{j\ne i}(j_{ij,i})_*\lambda_i|_{Y_{ij}}
 +\sum_{j\ne i}(j_{ij,i})_*\lambda_j|_{Y_{ij}},
\end{equation}
where $j_{ij,i}:Y_{ij}\to Y_i$ is the inclusion. Indeed the normal line of $Y_i$ has class $-\sum_{j\ne i}[Y_{ij}]$ by principality of the full fibre. This explains the diagonal sign. The other terms are transverse intersections.

\begin{proposition}\label{prop:unique}
The specialization of matching pairs identifies
\[
 \mathcal R=\{(a,a')\in P_D\oplus P_E:j_D^*a=j_E^*a'\}
\]
with $J^{\rm in}_{A,\ell}$ for any horizontal divisor $\A$ in a positive multiple of $L$ transverse to all strata with smooth generic fibre. It identifies $\mathcal R(m)^{\mathrm{Frob}=1}$ with $J_{A,\ell}$. The trace pairing of the specializations of two matching pairs is
\begin{equation}\label{eq:trace}
 \int_S \spc(a,a')\,\spc(b,b')=\int_D ab+\int_E a'b' .
\end{equation}
\end{proposition}

\begin{proof}
The weight-$n$ row of \eqref{eq:local} is exact in the form
\[
 H^nD_!(\Sx)_{(n)}\longrightarrow H^nU(\Sx)_{(n)}
       \longrightarrow H^n\chi(\Sx)_{(n)}\longrightarrow0,
\]
since $H^{n+1}D_!(\Sx)$ has weights at least $n+1$. The third term is the weight $n$ part of $H^n(S)^{I_v}$ by \eqref{eq:edge}. A matching representative $\alpha$ specializes into the image from $K_A$ exactly when $\alpha|_{\A}$ comes from $H^n D_!(\A)$. Indeed, on taking $\chi$ the vanishing of the restriction is the lifting criterion for the fibre. Equation~\eqref{eq:edge} is surjective for $K_A$ and injective for $S$ in this degree, so it gives the same criterion on inertia invariants. The identical argument works with $B$ in place of $A$. Explicitly, for $Y=A$ or $B$ the image of $(H^nK_Y)^{I_v}$ is the image of $H^n\chi(K_Y)$ in $H^n\chi(\Sx)$, hence the kernel of the arrow to $H^n\chi(Y)$. The obstruction is measured before applying the edge map on $Y$. Its left term in \eqref{eq:edge} is allowed to be nonzero.

The map $H^nD_!(\Sx)_{(n)}\to H^nD_!(\A)_{(n)}$ is onto. On each branch this follows by restricting $H^{n-2}$ to an ample cut of dimension $n-1$ and applying weak Lefschetz. Subtracting a lifted support class leaves a representative restricting to zero on $\A$. On each component this means exactly that it is primitive. Indeed restriction to the cut is zero if and only if the class annihilates $L H^{n-2}$ by duality and weak Lefschetz. Conversely a primitive pair restricts to zero and hence specializes into the required image.

The difference of any two such representatives is a support image. By \eqref{eq:matrix} it has the form $(j_{D*}u,-j_{E*}u)$. If the first coordinate is primitive, $j_{D*}(L_Fu)=0$. The Gysin map $j_{D*}$ on $H^n(F)$ is injective by duality and \eqref{eq:low}. The map $L_F:H^{n-2}(F)\to H^n(F)$ is an isomorphism with its twist. Thus $u=0$.

For the fixed-vector assertion uniqueness forces the pair representing a fixed class to be Frobenius fixed after the twist. Conversely a fixed primitive pair lifts uniquely in weight $n$ to $H^nU(K_A)$, since $H^{n-1}U(\A)$ has weights at most $n-1$. The natural map from $U(K_A)$ to $\chi(K_A)$ followed by the edge map sends this lift to an inertia invariant. Frobenius invariance then makes it a $G_v$-fixed lift. No exactness of Frobenius invariants on an arbitrary mixed representation is used.

Finally specialization respects cup products. In top degree the special fibre has a copy of the trace line for each component. A smooth point of either component away from the other can be lifted to a section over the strict henselization. The class of the section is computed in the smooth locus by purity and restricts to the point classes on the two fibres. Here one can restrict directly to the geometric generic point, which is the composite with the edge map in \eqref{eq:edge}. The two point classes therefore specialize to classes of degree one. The top trace is the sum, giving \eqref{eq:trace}.
\end{proof}

By Lemma~\ref{lem:primitive} and Proposition~\ref{prop:unique}, the map $\nu_\ell(x)=\spc(b^*x,0)$ is injective. Formula~\eqref{eq:trace} and $b_*[D]=[X]$ give its isometry property. Its image is primitive on $S$, since multiplication by $L$ commutes with specialization and is zero on the two components in weight $n+2$.

\begin{proposition}[The full primitive invariant space]\label{prop:full}
For this first modification the two images for $A$ are
\[
       J^{\rm in}_{A,\ell}=\big(P^n(S)^{I_v}\big)_{(n)},
       \qquad J_{A,\ell}=P^n(S)(m)^{G_v}.
\]
The trace form on $\mathcal R$ is nondegenerate, before taking Frobenius invariants.
\end{proposition}
\begin{proof}
Every primitive pair specializes to a primitive class by the same cup product argument. Conversely take a matching representative $(x,x')$ of an inertia invariant of weight $n$ which is primitive on $S$. We may add any pair $(j_{D*}u,-j_{E*}u)$ with $u\in H^{n-2}(F)(-1)$. Indeed the restrictions from $D$ supply all $u$ by \eqref{eq:low}, so these are precisely the support images in \eqref{eq:matrix}. Choose $u$ so that
\[
          L_D x+j_{D*}(L_F u)=0,\qquad L_D=L|_D.
\]
This is possible since $L_F$ and the Gysin map in this composite are isomorphisms, the latter by duality and \eqref{eq:low}. Write the new pair as $(a,a')$ and put $L_E=L|_E$.

To prove $L_Ea'=0$, pair with $H^{n-2}(E)$. By weak Lefschetz and the blowup formula these test classes are generated by restrictions from $P$ and by $j_{E*}H^{n-4}(F)$, with the Gysin twist understood. Against an ambient class the pairing is zero by \eqref{eq:trace} and primitivity on $S$ and $D$. Here the class from $P$ extends across the smooth ambient family, so one can apply the trace formula to its product with $L$ on the model. Against an exceptional class it vanishes since $j_E^*(L_Ea')=j_D^*(L_Da)=0$. This proves the first equality. Every $G_v$-fixed class after the twist is of weight $n$ before twisting, so Proposition~\ref{prop:unique} proves the second.

For nondegeneracy, let $N$ denote the space of support pairs just used, inside $H^n(D)\oplus H^n(E)$ with its sum pairing. The projection formula identifies the matching space without primitive conditions with $N^\perp$. Also $N\subset N^\perp$ since the two normal lines on $F$ are inverse to one another. Thus the full weight-$n$ inertia space $N^\perp/N$ has nondegenerate pairing by Poincar\'e duality and \eqref{eq:trace}. Its nonprimitive summand $LH^{n-2}(S)$ is entirely of this weight and inertia fixed, since $H^{n-2}(S)$ comes from the smooth ambient family. Hard Lefschetz makes the form on this summand nondegenerate. Its orthogonal complement in $N^\perp/N$ is precisely the primitive space just identified.
\end{proof}

\section{The second modification and two horizontal sections}\label{sec:second}

\subsection{Representing a specified functional}
For this step we retain the whole cycle with its coefficients. Testing the individual components separately could lose their relative scale.

The moving step is a version of Kleiman's smoothing theorem \cite[Theorem~5.8]{Smooth}. It gives a factorial multiple of a cycle up to a linear section, with control of intersections. We include the determinantal construction to obtain one \emph{connected} centre and to record the coefficient and the jet conditions used below.

\begin{lemma}\label{lem:onecycle}
On a smooth projective connected $2m$-fold $D$ with very ample class $L$, let $\beta\in\CH^m(D)_{\Q}$. There is a smooth connected $m$-fold $Z\subset D$, transverse to a prescribed smooth divisor $F$, with
\begin{equation}\label{eq:onecycle}
 [Z]=c_0\beta+c_1 L^m,\qquad c_0\in\Q^\times,\quad c_1\in\Q .
\end{equation}
The field is algebraically closed of arbitrary characteristic.
\end{lemma}
\begin{proof}
Clear denominators and take the indicated integral combination of structure sheaves of the components in $K_0(D)$. Its Chern character components in degrees below $m$ vanish and the component in degree $m$ is the given multiple of $\beta$ by Riemann--Roch for sheaves with support \cite{Fulton}. On a smooth projective variety it has a finite locally free resolution in the sense of virtual differences. Write the class as $E_1-E_2$ and take the kernel of a surjection $\OO(-dL)^N\to E_2$. Adding this kernel to $E_1$ gives a presentation $E-\OO(-dL)^N$. Add zero columns to the surjection if necessary so that $e=\rk E>m$. The lower Chern characters of $E$ are multiples of powers of $L$. By the Chern character formula, $c_m(E(tL))$ has the form \eqref{eq:onecycle}, with coefficient of $\beta$ equal to the clearing factor times $(-1)^{m-1}(m-1)!$.

Set $s=e-m$. Take $s+1$ general sections of $E(tL)$ for $t$ large. The locus of rank at most $s-1$ has expected codimension $2(m+1)>2m$ and is empty by evaluation at each point. The rank $s$ stratum has codimension $m$ in the matrix space and is smooth there. The sections supply all first jets, uniformly in the point, by relative Serre vanishing applied to the square of the diagonal ideal on $D\times D$. Failure of transversality at a point of that stratum imposes at least $2m-m+1$ additional independent conditions in the sense of codimension. Indeed, after imposing the rank condition on values, the differential to the $m$-dimensional normal space is arbitrary. The nonsurjective matrices have codimension $m+1$, so the combined codimension is $2m+1$. On $F$ the corresponding total is $2m$. Both exceed the dimension of the space of possible points. These jet counts apply in positive characteristic.

The kernel-line incidence variety in $D\times\PP^s$ is the regular zero locus of a section of $E(tL)\boxtimes\OO(1)$ and projects isomorphically to the degeneracy locus. Its fundamental class pushes to $c_m(E(tL))$. For connectedness use the Koszul resolution. For $i>0$ its term of degree $-i$ is
\[
 (\textstyle\bigwedge^i E^\vee)(-itL)\boxtimes\OO(-i).
\]
By Serre duality, Serre vanishing and cohomology of projective space, this term can contribute only in sheaf cohomology degree $2m+s=e+m$. Its total degree is at least $m>0$. Thus no differential can hit the constants in bidegree $(0,0)$, and there is no column to their right. It follows that $H^0(Z,\OO_Z)$ consists of the constants, which also proves nonemptiness. Smoothness and connectedness imply irreducibility.
\end{proof}

Apply Lemma~\ref{lem:onecycle} with $\beta=b^*z$ in the Chow ring, using the pullback between smooth varieties. All the chosen data descend after finite residue extension. Denote the blowup of $\Sx$ along $Z$ by $g:\widetilde{\Sx}\to\Sx$ and the exceptional divisor by $Q$. At a point of $Z\cap F$ take the semistable equation $xy=\pi$, with $D=(x=0)$. Transversality gives the ideal $(x,z_1,\ldots,z_m)$ of $Z$. In a $z_i$ chart one gets $z_i x' y=\pi$. In the $x$ chart the equation is $xy=\pi$. The same calculation away from $F$ uses $\pi$ in place of $x$. Hence the result is regular strictly semistable with the two strict transforms and $Q$.

The centre is a regular immersion. The blowup is the relative Proj of its Rees algebra and $g_*\OO(-Q)=\mathcal I_Z$. For large $a$ choose $m$ general sections $f_i$ of $\mathcal I_Z\otimes L^a$. Their transforms are sections of $g^*L^a(-Q)$ by the projection formula. As for the first modification, the sections obtained this way give an embedding for $a$ large. Their common zero locus on the blowup is a strictly semistable model $\T$ of relative dimension $m$. Write $T_D,T_E,T_Q$ for the three components. They are smooth and geometrically connected by the same transverse cutting and weak Lefschetz argument as before. For $m=1$ the centre on $E$ may be disconnected, but the blowup of $E$ remains connected. The exceptional divisor over $Z$ is one projective bundle. The intersections of components of $\T$ need not be connected. On pushing to the respective original branches one has
\begin{equation}\label{eq:component}
 g_*[T_Q]=[Z],\qquad
 g_*[T_D]=a^m L^m|_D-[Z],\qquad
 g_*[T_E]=a^m L^m|_E.
\end{equation}
Here and below $g$ also denotes the induced map to $\Sx$ on a cut. Indeed $m$ fibrewise linear equations on the exceptional $\PP^m$ cut one point over the generic point of $Z$. The centres in $D$ and $E$ have codimension $m$ and $m+1$ respectively. The two other formulas follow by expanding the power of the exceptional class in the blowup formula. When $m=1$ the blowup along the Cartier centre in $D$ is the identity and the formula subtracts that divisor.

\subsection{A common hyperplane with controlled reduction}

Take a sufficiently positive line bundle $M$ on $\T$ so that both $M$ and $M(T_Q)$ are relatively very ample and have enough sections over $O$. Choose general horizontal sections
\[
 \W_-\in|M|,\qquad \W_+\in|M(T_Q)| .
\]
They are transverse to all strata of the special fibre and have smooth generic fibres. On the generic fibre they are linearly equivalent. Their difference on the model has line bundle $\OO_{\T}(T_Q)$.

For the conormal rank estimate and the use of jets in a containing linear system, compare Long \cite[Lemma~4, especially (5)]{Long}. There two hypersurfaces contain the two slices separately and have the same reduction. Here one divisor must contain both images. The calculation below treats the square matrix on $D$, its corank-one stratum, and both strata involving $E$.

\begin{lemma}\label{lem:common}
The choices can be made so that a single horizontal divisor $\A\in|eL|$ on $\Sx$ contains the scheme images of both $\W_\pm$ and cuts each of $D,E,F$ transversely. Its generic fibre is smooth.
\end{lemma}
\begin{proof}
Let $\mathcal Z$ denote the scheme-theoretic union of the two images. Its structure sheaf injects into the direct sum of the corresponding direct images of structure sheaves, hence is flat over $O$. By properness the underlying special support is precisely the union of the images of the special fibres of $\W_\pm$. Its dimension is at most $m-1$. This assertion about supports does not require scheme-theoretic images to commute with reduction. The sections $f_i$ vanish on $\mathcal Z$ scheme-theoretically, since their pullbacks vanish on each $\W_\pm$. We estimate the rank of the differentials of the $f_i$ along the base locus on each stratum, including loci where the image need not be smooth.

On $D$ along $Z$ this is an $m$ by $m$ normal matrix. For general $f_i$, the locus of corank at least $j$ has dimension at most $m-j^2$. This follows by first fixing the point, using the surjection to the conormal space, then projecting the rank incidence. For $j\ge2$ the bound is strictly smaller than $m-j$, the rank on the stratum of exact corank $j$. For $j=1$ also consider the augmented $m$ by $(m+1)$ matrix in the total space. Its deficient locus has dimension at most $m-2$. Away from $F$ the extra conormal variable is $\pi$. On $Z\cap F$ the additional variable is $x$ in the displayed semistable chart. Although $xy=\pi$ has zero differential along the double locus on the closed fibre, $x,z_1,\ldots,z_m$ still give a basis of the conormal of $Z$ in the total space. Surjectivity to the full conormal space follows from global generation of the twisted ideal on the original model. Equivalently, use the linear system on the blowup restricted to the exceptional projective bundle.

At the generic point of every $(m-1)$-dimensional component of the corank-one locus the augmented matrix has full rank. Its kernel gives a single point in the exceptional projective space. There are finitely many such generic points. Over each of them the entire fibre of $\T\to\Sx$ is that point of the exceptional projective space. Base point freeness allows both $\W_\pm$ to avoid it. This choice is made after the $f_i$ have been fixed. Thus the intersection of the base locus with this corank-one stratum has dimension at most $m-2$. If a bound is negative it means the corresponding locus is empty.

For clarity the normal spaces in this calculation use the following dimensions. At a point of $Z\cap F$ the equations of the centre restricted to $D$, $E$ and $F$ are $(z_1,\ldots,z_m)$, $(x,z_1,\ldots,z_m)$ and $(z_1,\ldots,z_m)$, respectively. On $E$ the centre has dimension $m-1$ and codimension $m+1$. The rank $m-j$ stratum has dimension at most $m-1-j(j+1)$. On $F$ the corresponding bound is $m-1-j^2$. Both are strictly below $m-j$ for $j>0$. Outside the centre transverse cutting gives full rank wherever all equations vanish. In every full-rank case the base locus has dimension at most $m-1$.

For $e$ large the system $\mathcal I_{\mathcal Z}(eL)$ supplies arbitrary first jets away from the base locus on the special fibre. This uses flatness of $\mathcal Z$ to identify the reduction of the ideal with the ideal of the scheme-theoretic special fibre, followed by Serre vanishing and jet generation. At a base point it contains the $f_i$ times arbitrary sections of $(e-a)L$. Hence on each of the preceding strata the codimension of the singularity condition for a divisor is greater than the dimension of the possible base points. A general section is transverse on all three strata. Indeed the incidence of singular points on any one stratum has dimension strictly less than that of the space of sections. The chosen section over the residue field lifts by Serre vanishing on the model over $O$. At a double point, cutting by a parameter independent of the two branch coordinates preserves the equation $xy=\pi$. At a smooth point the ordinary relative Jacobian criterion applies. These charts give a regular strictly semistable horizontal divisor near its special fibre. Its generic fibre is smooth by properness, since the complement of the semistable locus is closed and its image would otherwise contain the closed point. The finitely many open conditions can be met after a finite residue extension.
\end{proof}

The lemma gives actual maps $\W_\pm\to\A$ and hence a diagram of models for \eqref{eq:diagram}. Only the pullbacks along the transverse maps $\W_\pm\hookrightarrow\T$ will require a computation with Gysin maps.

\section{Reading the functional}\label{sec:read}

\begin{proposition}\label{prop:read}
Under the identification of Proposition~\ref{prop:unique}, $J^{\rm in}_{B,\ell}$ is the kernel in $\mathcal R$ of
\begin{equation}\label{eq:functional}
 \mathcal R\longrightarrow\Q_\ell(-m),\qquad
 (a_D,a_E)\longmapsto\int_D a_D\,b^*z_\ell .
\end{equation}
Here $a_D$ is untwisted and $z_\ell$ has twist $m$. The assertion for $J_{B,\ell}$ is obtained by twisting the kernel and taking Frobenius invariants.
\end{proposition}

\begin{proof}
Let $w$ belong to $J^{\rm in}_{B,\ell}$. Choose a weight $n$ matching representative $\alpha$ on $\Sx$ by \eqref{eq:local} and \eqref{eq:edge}. Its restriction to $U(B)$ maps to zero in $\chi(B)$ by the kernel criterion of Proposition~\ref{prop:unique}. Apply the exact weight functor to the localization triangle on the diagram. The restriction therefore comes from some $\lambda\in H^nD_!(B)_{(n)}$. Take the projection $\lambda_A$ to $H^nD_!(\A)$ and lift it to $\lambda_S\in H^nD_!(\Sx)_{(n)}$ as in Proposition~\ref{prop:unique}. We now make two simultaneous subtractions in the commutative diagram.
\[
 \alpha\longmapsto\alpha-\im_U(\lambda_S),
 \qquad
 \lambda\longmapsto\lambda-\res_B(\lambda_S).
\]
The new $\alpha$ is the unique primitive pair representing $w$. The new $\lambda$ has zero projection to $H^nD_!(\A)$. The two projections of a class in $H^nD_!(B)$ have equal restrictions to $H^nD_!(\W_+)\oplus H^nD_!(\W_-)$. Thus its projection $\lambda_T$ to $H^nD_!(\T)$ restricts to zero in each of these groups. We need no injectivity assertion on the map from the support of the diagram to the sum of the vertex supports. This argument avoids any assumption of transversality for the maps from $\W_\pm$ to $\A$.

Represent $\lambda_T$ by classes $\lambda_i\in H^{n-2}(T_i)(-1)$ on $i=D,E,Q$. For a horizontal divisor $\W$ transverse to the components, the sum of top traces of the restrictions is
\[
  \sum_i\int_{T_i}\lambda_i\,c_1(\OO(\W)|_{T_i}).
\]
Indeed Lemma~\ref{lem:support} computes restriction by ordinary pullback. The sum of top traces descends to the support quotient on $\W$ since the two Gysin images from a double intersection have opposite signs and equal traces. Hence the two zero restrictions give
\begin{align}
 0&=\sum_i\int_{T_i}\lambda_i\,c_1(\OO(T_Q)|_{T_i})\nonumber\\
  &=\sum_{i\ne Q}\int_{T_i\cap T_Q}
                 \big(\lambda_i|_{T_i\cap T_Q}-\lambda_Q|_{T_i\cap T_Q}\big)
   =\int_{T_Q}g^*\alpha .\label{eq:laplace}
\end{align}
The negative terms are precisely the self-intersection of $T_Q$. The final equality is the trace of the $Q$-component of \eqref{eq:matrix}, since $\im_U(\lambda_T)=g^*\alpha$. On the left, integration of the class of the vertical divisor uses $T_Q|_{T_Q}=-\sum_{i\ne Q}[T_i\cap T_Q]$. It holds in the presence of triple intersections as the support presentation in weight $n$ has only the indicated pair relations. Equations~\eqref{eq:component} and \eqref{eq:onecycle} now give $0=c_0\int_D a_D b^*z_\ell$, using $La_D=0$.

Conversely, take a primitive matching pair annihilated by \eqref{eq:functional}. It vanishes on $\A$. The three integrals of its restrictions to $T_i$ vanish by \eqref{eq:component} and \eqref{eq:onecycle}, since both entries are primitive. Since $n=2\dim T_i$ and each branch is geometrically connected, its top trace is an isomorphism and the restrictions vanish. Lemma~\ref{lem:support} gives zero in $H^nU(\T)_{(n)}$. In the long exact sequence for the fibre $U(B)$, the term to the left of $H^n U(B)$ is $\bigoplus_\pm H^{n-1}U(\W_\pm)=0$, since $\dim(\W_\pm)_0=m-1$. The class thus vanishes in $H^nU(B)$ and lifts to $H^nU(K_B)$. Specialization gives the asserted inertia lift.

For a Frobenius-fixed input after twisting, uniqueness in Proposition~\ref{prop:unique} supplies a fixed representative. Its weight $n$ lift to $H^nU(K_B)$ is unique because $H^{n-1}U(B)$ has weights at most $n-1$. Indeed $H^{n-1}U(B)$ is an extension of a subspace of $H^{n-1}U(\T)\oplus H^{n-1}U(\A)$ by a quotient of $\bigoplus_\pm H^{n-2}U(\W_\pm)$. The first has weights at most $n-1$ and the second has weights at most $n-2$. The lift is fixed after twisting and specializes to a $G_v$-fixed lift.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:geom}]
When $z_\ell$ is primitive, $(b^*z_\ell,0)$ is a matching primitive pair, Frobenius fixed after twisting over the chosen residue field. By \eqref{eq:trace}, the functional \eqref{eq:functional} is pairing with its specialization. This proves \eqref{eq:hyperplane}. For general $z_\ell$, if it is nonzero then $b^*z_\ell$ is nonzero modulo $LH^{n-2}(D)$ by Lemma~\ref{lem:matching}. Duality gives an $a_D\in P_D$ detecting it. The same lemma supplies a matching $a_E\in P_E$. Thus \eqref{eq:functional} is nonzero. If $z_\ell=0$ the functional vanishes identically. This proves \eqref{eq:inertiatest}.

For a finite list perform the first modification once, after descending all cycles, the polarization and the chosen embeddings to the same field. Choose the later data separately for each cycle and take a common finite residue extension, realized by an unramified extension at the chosen place. Use Frobenius for that field throughout. Proposition~\ref{prop:unique} identifies all the $J_{A,\ell}$ with the specialization of the same $\RR(m)^{\Fr=1}$ inside the same $H^n(S)(m)$. No assertion about a single divisor containing all the auxiliary loci is needed.
\end{proof}

\begin{remark}[A surface check]
For $m=1$ the centre on $D$ is Cartier. The exceptional curve contributes $[Z]$ and the strict branch contributes $aL|_D-[Z]$. For the two horizontal cuts on the resulting curve model, \eqref{eq:laplace} is a difference of weighted degrees on its dual graph. Omitting the diagonal self-intersection changes that difference even in this dimension.
\end{remark}

\section{Fixed vectors, discriminants and linear relations}\label{sec:sign}

\subsection{Eliminating a separate rank comparison}
Let $R_\ell=\RR(m)$ and let $\Frob=\Fr$ denote geometric Frobenius on this twisted space. Identify $R_\ell^\Frob$ with $J_{A,\ell}$ by Proposition~\ref{prop:unique}. The signed trace form on $R_\ell$, given by \eqref{eq:trace}, is invariant. It is nondegenerate by Proposition~\ref{prop:full}. Its restriction to the fixed space requires a separate argument.

\begin{lemma}[The fixed-vector test]\label{lem:fixed}
Suppose
\begin{equation}\label{eq:one}
 \ker(\Frob-1)\cap\im(\Frob-1)=0\qquad\text{on }R_\ell .
\end{equation}
This condition is equivalent to nondegeneracy of $q_\ell$ on $J_{A,\ell}$. Then for every prescribed middle cycle $z$ defined over the chosen residue field,
\begin{equation}\label{eq:rank}
 \dim J_{A,\ell}-\dim J_{B,\ell}
       =\begin{cases}0&\text{if }z_\ell=0,\\
                      1&\text{if }z_\ell\ne0 .
         \end{cases}
\end{equation}
More generally, restriction of \eqref{eq:injfunctional} to the fixed space in the argument is injective on the space of Frobenius-fixed classes in $H^n(X)(m)$.
\end{lemma}
\begin{proof}
For $u=(\Frob-1)x$ and $y\in R_\ell^\Frob$, invariance gives
\[
 q_\ell(u,y)=q_\ell(x,(\Frob^{-1}-1)y)=0 .
\]
By nondegeneracy on $R_\ell$ and rank--nullity, $(\Frob-1)R_\ell$ is the entire orthogonal complement of the fixed space. Its intersection with that space is the radical of the restricted form. Under \eqref{eq:one}, rank--nullity gives the direct sum $R_\ell=R_\ell^\Frob\oplus(\Frob-1)R_\ell$. A fixed functional kills the second summand, so is determined by the first. Apply this to the equivariant injection \eqref{eq:injfunctional}. For an algebraic class the kernel on the first summand is precisely $J_{B,\ell}$ by Proposition~\ref{prop:read}. This proves \eqref{eq:rank}.
\end{proof}

The hypothesis matters even for an isometry of a nondegenerate form. On a basis $e_1,e_2,e_3$ let $N$ send $e_3$ to $e_2$, $e_2$ to $e_1$ and $e_1$ to zero. Give the form the only nonzero entries $q_{13}=q_{31}=1$ and $q_{22}=-1$. Then $N$ is skew-adjoint, so $\Frob=1+N+N^2/2$ preserves the form. The nonzero fixed functional $q(e_1,-)$ vanishes on the entire fixed line $\Q_\ell e_1$.

\subsection{The determinant argument}\label{sec:detargument}
\begin{proof}[Reduction of Theorem~\ref{thm:sign} to Condition~\ref{cond:det}]
Assume Condition~\ref{cond:det} in this argument. First work over $\ol{\F}_p$. By Lemma~\ref{lem:fixed} and the dimension clause of the condition, vanishing of a middle algebraic class is independent of $\ell\ne p$. For a cycle of codimension $r$ on a $d$-fold with $d>2r>0$, cut by general sufficiently ample divisors down to dimension $2r$. The last restriction in degree $2r$ is injective by weak Lefschetz and the earlier ones are isomorphisms. If $d<2r$ pull back to $X\times\PP^{2r-d}$ and use a section of the projection. Codimension zero follows from the components. Applying the same argument to $h^{d-2r+1}z$ when $2r\le d$ proves independence of primitivity. This uses the test on arbitrary classes.

Now take $d=2r=2m>0$ with $z_\ell$ primitive and nonzero at one prime, hence at every $\ell\ne p$. Put $N=(-1)^m\deg(z^2)$. By \eqref{eq:hyperplane} the vector $v_{z,\ell}$ is orthogonal to $J_{B,\ell}$. If it belonged to this subspace, it would be in its radical, which is zero. Thus $N\ne0$ and
\[
 (J_{A,\ell},q_\ell)=(J_{B,\ell},q_\ell)\ \perp\ \langle N\rangle .
\]
The value on the last line is $N$ by isometry. Taking determinants gives $[N]=[d_A/d_B]$ in $\Q_\ell^\times/\Q_\ell^{\times2}$. A nonzero rational number which is a square in every $\Q_\ell$ away from a finite set is a rational square. Indeed a nontrivial quadratic field has infinitely many unramified inert primes by Chebotarev. Apply this to $N d_B/d_A$. Positivity of both representatives gives $N>0$.

For $d>2r>0$, restrict to a general complete intersection $Y$ of dimension $2r$ cut by multiples of $h$. Besides injectivity in degree $2r$, this preserves primitivity. Indeed every class of degree $2r-2$ on $Y$ comes from $X$, and pairing it with $hz|_Y$ gives a multiple of a pairing with $h^{d-2r+1}z$. The intersection number on $Y$ is the desired number times the product of the positive degrees. The case $r=0$ follows from positivity of the degree of an ample class on every component. This proves the assertion over $\ol{\F}_p$, treating connected components separately.

Over any algebraically closed field of characteristic $p$, descend the finite set of data to a finitely generated extension of $\F_p$. Shrink a smooth integral model so the family is smooth projective, the polarization stays ample and the finitely many cycles are flat of the required codimension. Smooth proper base change and compatibility of cycle classes with specialization give lisse sections for the classes and their indicated products with $h$. Zero or nonzero can be tested on any one geometric closed fibre, and the intersection number is constant. This reduces to the case just treated.
\end{proof}

\begin{remark}
If a positive rational space $J_A$ with rational subspace $J_B$ is available, one can equivalently choose a rational generator of $J_B^\perp$. The unknown scale of $v_{z,\ell}$ is then squared. An isomorphism only over $\ol{\Q}_\ell$ loses the square class. A single coefficient prime is also insufficient for this argument. Once the rank test transports nonvanishing and primitivity to all primes, the determinant comparison itself need hold only away from a finite set.
\end{remark}

\subsection{Linear relations without a sign assumption}
For a finite list the geometry gives several hyperplanes in a common space. The following application only requires rational descent of the subspaces, together with \eqref{eq:one}. It makes no use of the sign of a discriminant.

\Needspace{9\baselineskip}
\begin{theorem}[Descent of relations]\label{thm:relations}
Assume that for each finite list in Theorem~\ref{thm:geom} one can choose a common field and diagrams as in Sections~\ref{sec:ambient}--\ref{sec:read} such that the inclusions
\[
          J_{B(z),\ell}\ \subset\ J_{A,\ell}
\]
are obtained simultaneously by scalar extension from a diagram of rational vector spaces, and that \eqref{eq:one} holds. For a smooth projective $X$ over an algebraically closed field of characteristic $p$ and cycles $z_1,\ldots,z_t\in\CH^r(X)_\Q$, there exists $U\subset\Q^t$ such that
\[
 \ker\left(\Q_\ell^t\longrightarrow H^{2r}(X)(r),\
              (a_i)\longmapsto\sum_i a_i\cl_\ell(z_i)\right)
                 = U\otimes_\Q\Q_\ell\qquad(\ell\ne p).
\]
One may take for $U$ the rational relations at any one prime.
\end{theorem}
\begin{proof}
By the same restrictions, products and spreading as above, it suffices to treat a connected $2m$-fold over $\ol{\F}_p$ in middle degree. For spreading, all the classes in a list are sections of a single lisse sheaf at each prime. Their linear relations are unchanged by transport between the two geometric fibres. Components give intersections of kernels. Degree zero is immediate.

Adjoin $z_0=h^m$ and include all pairwise sums in the test list before choosing the common field. Write $J$ for the rational model of $J_{A,\ell}$. Let $f_{i,\ell}\in J^\vee\otimes\Q_\ell$ be the actual functional \eqref{eq:injfunctional} restricted to the fixed space. Lemma~\ref{lem:fixed} shows that relations on these functionals are exactly relations on the classes, including for coefficients in $\Q_\ell$. Zero columns are recognized by \eqref{eq:rank} and can be set aside. For every remaining column its kernel specifies a rational line $L_i\subset J^\vee$. The sum test specifies the line of $f_{i,\ell}+f_{j,\ell}$ whenever that sum is nonzero. The use of the same representative space in Proposition~\ref{prop:unique} ensures literal addition of the functionals. The centre for a sum can involve its own nonzero multiplier $c_0$ in \eqref{eq:onecycle}, which disappears on passing to the kernel.

Choose $b_i\in L_i\setminus\{0\}$ and write $f_{i,\ell}=t_{i,\ell}b_i$. For $L_i\ne L_j$, the sum line has a generator $\alpha b_i+\beta b_j$ with $\alpha,\beta\in\Q^\times$. Thus $t_{i,\ell}/t_{j,\ell}=\alpha/\beta$ for every $\ell$. If at least two lines occur, the graph connecting indices on distinct lines is connected. All columns are therefore rational columns times one common nonzero scalar at each $\ell$. Its value is immaterial for the kernel. If there is only one line, all classes are proportional to $h^m$ by injectivity. Their ratios to this class are $\deg(z_i h^m)/\deg(h^{2m})$, independent of $\ell$. Restrict the resulting relation space to the original coordinates.
\end{proof}

The rational kernel assertion has further consequences by van Dobben de Bruyn \cite[Theorem~1, Theorem~4.6 and Remark~4.8]{vdB}. Under the hypotheses of Theorem~\ref{thm:relations}, the ranks in each source degree of rational algebraic correspondences on smooth projective varieties and the compactly supported Betti numbers of separated schemes of finite type are independent of $\ell\ne p$. Indeed the rational assertion over $\ol{\F}_p$ follows by testing single cycles, so his equivalence and spreading statement apply. The vanishing test in Section~\ref{sec:detargument} gives the same consequences once Condition~\ref{cond:det} is verified in Proposition~\ref{prop:sign}. For a complementary rank criterion for numerical equivalence in a fixed realization see \cite[Proposition~6.1]{Spark}. In Theorem~\ref{thm:relations}, testing the sums is the additional step that controls coefficients in $\Q_\ell$. For the good-reduction comparison of relations see \cite[Theorem~3(1)]{Long}.

\subsection{A global class and a test at a single coefficient prime}\label{sec:single}

There is another route to the sign. An auxiliary algebraic class on $S$ fixes the scale of the vector in \eqref{eq:hyperplane}. In this argument neither primitivity at a second prime nor descent of a discriminant is needed.

\begin{lemma}[Extension to the ambient variety]\label{lem:ambientclass}
For a finite list of middle cycles on $X$ we may choose the first modification so that each $z$ on the list is the restriction of a cycle $y$ with rational coefficients on the ambient family, primitive for $H$ on its fibres. Its restriction $w(z)$ to $S$ is a primitive algebraic class over $K$. For each $\ell$ such that $z_\ell$ is primitive,
\begin{equation}\label{eq:project}
    w(z)_\ell\in J_{A,\ell},\qquad
    w(z)_\ell-\nu_\ell(z_\ell)\in J_{B(z),\ell},\qquad
    \nu_\ell(z_\ell)\perp J_{B(z),\ell}.
\end{equation}
The cycle on the ambient family restricts to $z$ on $X$ inside the ambient special fibre. We do not need a lifting of the pair $(X,z)$.
\end{lemma}
\begin{proof}
As in the proof of Lemma~\ref{lem:onecycle}, each $z$ can be expressed in the rational Chow ring in terms of $h$ and Chern classes of finitely many globally generated bundles. This also follows from the universal quotient construction in \cite[proof of Theorem~5.8]{Smooth}. For each such bundle $E$ add to $P_0$ in Lemma~\ref{lem:ambient} the two Grassmannians for $E$ and $E^\vee(kh)$ with $k$ sufficiently large. The determinants contribute only a multiple of $h$ in their sum. Repeat the tangent bundle construction with this enlarged product, keeping the original bundle $B_0$ that restricts to $T_X$. Write $P^\circ,H^\circ$ for the resulting ambient variety and polarization, and $N=\dim P^\circ$. Universal classes give a lift $y^\circ$ of $z$ there.

Now take $P=P^\circ\times\PP^m$, with $X$ constant in the last factor, and $H=H^\circ+t$, where $t$ is its hyperplane class. This adds $m$ trivial normal directions, and $c=N-m$ is the new codimension. The rational Chow rings on the fibres of $P^\circ$ are identified with the even cohomology rings with twists, after extension of coefficients, by Schubert calculus and the projective bundle formula. They have a common rational presentation over the base. Thus hard Lefschetz gives the same rational primitive decomposition on every fibre. Write
\[
 y^\circ=\sum_{r=0}^m (H^\circ)^r a_r,\qquad
             (H^\circ)^{l_r+1}a_r=0,\qquad l_r=N-2m+2r.
\]
Replace the $r$-th term by
\[
  \sum_{i=0}^r b_i (H^\circ)^{r-i}a_r\,t^i,\qquad
  b_0=1,\qquad
  b_{i+1}=-b_i\,\frac{(r-i)(l_r-r+i+1)}{(i+1)(m-i)}\quad(0\le i<r).
\]
This is the usual primitive vector in a tensor product of two Lefschetz strings. Indeed on a string of length $l+1$ with basis $e_j$, raising sends $e_j$ to $e_{j+1}$ and lowering sends $e_j$ to $j(l-j+1)e_{j-1}$, with zero at the ends. The recurrence kills the sum of the two lowering operators. For the sum $U$ of the raising operators and the sum $D_0$ of the lowering operators, the displayed vector $v$ therefore satisfies
\[
       D_0 U^k v=k(l_r+m-2r-k+1) U^{k-1}v .
\]
This follows by commuting the operators on the two strings. Taking the least $k>0$ such that $U^kv=0$ for $v\ne0$ gives $k=l_r+m-2r+1=c+1$. The sum $y$ of the replacement terms satisfies $H^{c+1}y=0$ and still restricts to $z$ since $t|_X=0$.

As $[S]=(dH)^c$ in the generic ambient variety and all of $H^{n-2}(S)$ comes from there, $w(z)=y|_S$ is primitive by the projection formula. Thus $w(z)_\ell\in J_{A,\ell}$ by Proposition~\ref{prop:full}. When $z_\ell$ is primitive, the $D$-entry of the matching pair from $y$ is $b^*z_\ell$, already primitive. The correction in the proof of Proposition~\ref{prop:full} is then zero. Subtracting $(b^*z_\ell,0)$ leaves a pair with zero first entry. Proposition~\ref{prop:read} and \eqref{eq:hyperplane} give \eqref{eq:project}.
\end{proof}

\begin{proposition}[One-prime sign criterion]\label{prop:oneprime}
Fix $\ell\ne p$ and $0\ne z_\ell$ primitive. Use Lemma~\ref{lem:ambientclass}. Each of the following conditions suffices for $(-1)^m\deg(z^2)>0$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At this prime the pair $J_{B(z),\ell}\subset J_{A,\ell}$, the form $q_\ell$ and the vector $w(z)_\ell$ are obtained by scalar extension from rational data with a positive definite form.
\item After an abstract field embedding $\Q_\ell\hookrightarrow\C$ there is an injective complex linear map from the extended $J_{A,\ell}$ to a space with a symmetric bilinear form $Q$ and an antilinear involution $J$ such that $Q(x,Jx)>0$ for $x\ne0$. The pullback of $Q$ is a positive real multiple of the extended $q_\ell$. The image of $w(z)_\ell$ is fixed by $J$ and the image of the extended $J_{B(z),\ell}$ is stable under $J$.
\end{enumerate}
\end{proposition}
\begin{proof}
In (i) the orthogonal projection of the rational vector onto the complement of the rational subspace is rational. Its scalar extension is $\nu_\ell(z_\ell)$ by \eqref{eq:project}. The value of the form is the rational number in question and the vector is nonzero.

In (ii) write $B'$ for the smaller image, $w$ for the specified vector and $v$ for the image of $\nu_\ell(z_\ell)$. By $J$-stability and strict positivity $B'$ is nondegenerate. The form $Q(x,Jy)$ is Hermitian by polarization, so $Q(Jx,Jy)=\overline{Q(x,y)}$. Both $v$ and $Jv$ belong to $w+B'$ and are orthogonal to $B'$. Their difference lies in the radical of $B'$, hence $v=Jv$. Now $Q(v,v)=Q(v,Jv)>0$. The original value is rational, so the field embedding leaves it unchanged.
\end{proof}

For the full conjecture at a fixed prime, either test need only be made for primitive nonzero middle classes at that prime. The complete intersection and spreading arguments of Theorem~\ref{thm:sign} then apply prime by prime. In (ii) the only stability required of a varying image concerns the smaller space. No assertion of algebraicity of the orthogonal projection on $S$ is involved.

\subsection{Recovering the actual functionals}\label{sec:normalize}

Let $f_{z,\ell}$ denote the functional \eqref{eq:injfunctional} on $J_{A,\ell}$. We can normalize it before testing primitivity of $z_\ell$. This strengthens the recovery of relations when the rational comparison also respects global algebraic classes.

\begin{lemma}[The middle Lefschetz involution]\label{lem:scale}
Write a middle class on $X$ as $y_\ell=\sum_{k=0}^m h^k p_k$ with $p_k$ primitive of degree $n-2k$. Put
\[
              \epsilon_h y_\ell=\sum_{k=0}^m(-1)^k h^k p_k .
\]
This is $(-1)^m$ times the Lefschetz star in middle degree, with the convention of \cite[\S2.2]{Ji}. See also \cite{Kleiman}. For middle cycles $z,y$ in Lemma~\ref{lem:ambientclass}, the primitive matching representative of $w(y)_\ell$ has $D$-entry $a(y)$ satisfying
\begin{equation}\label{eq:reflection}
 b_*a(y)=\epsilon_h y_\ell,\qquad
 f_{z,\ell}(w(y)_\ell)=\int_X z_\ell\,\epsilon_h y_\ell .
\end{equation}
In particular include $h^m$ and put $\rho=(-1)^m w(h^m)$. Then
\[
                f_{z,\ell}(\rho_\ell)=\deg(z h^m)
\]
for every middle cycle $z$ and every $\ell\ne p$.
\end{lemma}
\begin{proof}
The $D$-entry before the unique correction of Proposition~\ref{prop:full} is $b^*y_\ell$. The correction is linear in that entry, so it suffices to calculate it on $h^k p_k$ separately. This does not require $p_k$ to be algebraic. Put $\delta=ds$, so that $L_D=\delta b^*h+\xi$. We claim that the corrected entry of this summand is
\[
   a_k=\sum_{i=0}^k \gamma_i\,\delta^{-i}\xi^i b^*(h^{k-i}p_k),
   \qquad \gamma_i=(-1)^i\binom ki\binom{k+i}{k}\binom ci^{-1}.
\]
Indeed the constant term is $b^*(h^k p_k)$ and the difference lies in the image of $j_{D*}$ since $\xi=[F]$. It remains to show $L_Da_k=0$. For $0\le j\le k$ one has
\begin{equation}\label{eq:moments}
              A_j=\sum_{i=0}^k \gamma_i\binom c{i+j}=(-1)^{k+j}.
\end{equation}
After removing $(-1)^i\binom ki$ the summand is the value at $i$ of
\[
       \frac{1}{k!}\prod_{a'=j+1}^k(i+a')
                         \prod_{b'=0}^{j-1}(c-i-b').
\]
It has degree $k$ and leading coefficient $(-1)^j/k!$. The $k$-th finite difference proves \eqref{eq:moments}.

On $U$ the relation is $\xi^{c+1}=0$ and $[D]=(\xi+\delta h)^c$. For $0\le j<m$ and $u\in H^{n-2-2j}(X)$ integrate $L_Da_k$ against $\xi^j b^*u$. The result is
\[
 \delta^{j+1}\left(\sum_i\gamma_i\binom{c+1}{i+j+1}\right)
                   \int_X h^{k+j+1}p_k u .
\]
For $j<k$ the sum is $A_j+A_{j+1}=0$. For $j\ge k$ use $h^{2k+1}p_k=0$. These tests span by weak Lefschetz. The same integration without $L_D$ against $b^*x$ for any middle class $x$ gives $A_0\int_X x h^k p_k$. Hence $b_*a_k=(-1)^k h^k p_k$. Summing proves \eqref{eq:reflection}, and $\epsilon_h(h^m)=(-1)^m h^m$ gives the normalization.
\end{proof}

\begin{corollary}\label{cor:actual}
Suppose the common rational comparison of the inclusions in Theorem~\ref{thm:relations} is available for the enlarged first modification and carries $\rho_\ell$ to one rational vector $\rho$. Then all $f_{z_i,\ell}$ in a finite list come from rational functionals on that model, provided the comparison includes the tests for $h^m$ and $z_i+h^m$. This conclusion requires no semisimplicity assumption.
\end{corollary}
\begin{proof}
If $\deg(z h^m)\ne0$, the rational kernel and the prescribed value at $\rho$ determine a unique rational functional, which extends to $f_{z,\ell}$ at every prime. This applies to $h^m$ itself. If the degree vanishes, apply the argument to $z+h^m$ and subtract the functional of $h^m$. To infer injectivity on classes from these normalized functionals one still uses Lemma~\ref{lem:fixed}.
\end{proof}

\subsection{The pairing on each Lefschetz summand}

The preceding calculation recovers more than the alternating sum. We give the argument since it does not require algebraicity of any Lefschetz projector.

\begin{proposition}\label{prop:triangular}
Suppose the inclusions for the enlarged diagrams of Lemma~\ref{lem:ambientclass} have common rational models for finite lists, with all the specified global classes $w(y)$ rational in those models. Let $X$ be a smooth projective $d$-fold over an algebraically closed field of characteristic $p$. For rational codimension-$r$ cycles $x,y$ and an ample class $h$, write
\[
  x_\ell=\sum_{k=k_0}^r h^k x_{k,\ell},\qquad
  y_\ell=\sum_{k=k_0}^r h^k y_{k,\ell},\qquad
  b=d-2r,\qquad k_0=\max(0,-b),
\]
with primitive coefficients of degree $2r-2k$. For each $k$ the number
\[
             B_{k,\ell}=\int_X h^{b+2k} x_{k,\ell}y_{k,\ell}
\]
is the image of a single rational number independent of $\ell\ne p$. Neither positivity nor \eqref{eq:one} is required.
\end{proposition}
\begin{proof}
The case $d=0$ is immediate. We may work component by component. First take the base field to be $\ol{\F}_p$. In positive even dimension and middle degree, Corollary~\ref{cor:actual} and \eqref{eq:reflection} give rationality and independence for the pairing with $\epsilon_h$. In making the comparison include the normalization and sum tests in that corollary.

For $k_0\le a\le r$ let $N=b+2a\ge0$, take $Y=X\times\PP^N$ with polarization $H=h+t$ and use the two middle cycles $h^{b+a}x,h^{b+a}y$ pulled back from $X$. Here $t$ is the hyperplane class on the second factor. We claim
\begin{equation}\label{eq:triangular}
 (-1)^d\int_Y (h^{b+a}x_\ell)\,\epsilon_H(h^{b+a}y_\ell)
   =\sum_{k=a}^r (-1)^{a+k}\binom{b+a+k}{b+2a} B_{k,\ell}.
\end{equation}

To check the coefficients, on a Lefschetz string $e_j=U^je_0$ of length $l+1$ use the lowering operator $D_0$ of Lemma~\ref{lem:ambientclass}. The usual Weyl element
\[
  W=\exp(U)\exp(-D_0)\exp(U),\qquad
  W e_j=(-1)^j\frac{j!}{(l-j)!}e_{l-j},
\]
acts in the middle by $\epsilon$. Indeed model $e_j$ by $l!X_0^{l-j}X_1^j/(l-j)!$, with $U=X_1\partial_{X_0}$ and $D_0=X_0\partial_{X_1}$. The displayed product sends $X_0$ to $X_1$ and $X_1$ to $-X_0$. On the product the lowering operators add, just as the raising operators do. To see uniqueness, their sum has the required commutator $[D_0,U]$, acting by dimension minus cohomological degree. A difference of two such lowering operators commutes with $U$ and lowers degree by two. It kills each primitive vector of degree $i$ on a $D$-fold since $U^{D-i+1}$ kills that vector and is injective in degree $i-2$. Thus $W$ on the product is the tensor product.

Terms $k<a$ in $h^{b+a}y_\ell$ vanish by primitivity. On each remaining term take $l=b+2k$, $j=b+a+k$ on $X$ and the bottom vector on $\PP^N$. The result of applying $\epsilon_H$ is
\[
       (-1)^{b+a+k}\frac{(b+a+k)!}{(k-a)!\,N!}\,
                         h^{k-a}y_{k,\ell}\,t^N .
\]
On integration only the matching primitive index of $x_\ell$ contributes, since an unequal pair puts more powers of $h$ than permitted on the shorter string. This proves \eqref{eq:triangular}, including the factor $(-1)^d$ since $b\equiv d\bmod 2$. The matrix on the right is upper triangular with diagonal $1$. Descending in $a$ proves the assertion. Finally the Lefschetz decomposition is preserved by transport in a smooth projective family with polarization, by uniqueness and hard Lefschetz. Spreading as in Theorem~\ref{thm:sign} completes the proof.
\end{proof}

This statement concerns scalars. It neither represents the primitive components by cycles nor assigns the predicted signs to their individual pairings.

\section{Comparison on ordinary pairs}\label{sec:inputs}

We keep the geometric statements above independent of the arithmetic tensor curve. In this section and Section~\ref{sec:real} we use the comparison theorems of OpenAI and the constructions of their maps. We use one choice of arithmetic throughout. Admissible prices exist by \cite[Theorem~2.2]{ATC1}. Fix one and the marked tower, embeddings and prolongations of \cite[Theorem~9.2 and Lemma~9.3]{ATC29}. We write XIII and XXIX for \cite{ATC13} and \cite{ATC29} in the versions linked below. We shall compare two specified rational spaces of tuples and compute the conjugation on one specified complex comparison.

\subsection{Realizing the entire square by one ordinary pair}
There is a direct way to avoid a compatibility assumption on cones of abstract systems. In the generic fibre $T\subset S$ and $A\subset S$ are closed, since both blowups are isomorphisms there. Set
\[
 S'=S\times\mathbf A^1,\quad T'=T\times\mathbf A^1,\quad A'=A\times\mathbf A^1,
 \qquad W'=(W_+\times\{0\})\sqcup(W_-\times\{1\}) .
\]
Choose finitely many sections of a sum of line bundles on $T'$ which cut out $W'$ scheme-theoretically, with the line bundles restricted from $S'$. For example take generators of the ideal twisted by a sufficiently high power of the ample class of $S$, using projectivity over the affine line. Write these sections as one section of a vector bundle $\mathcal E|_{T'}$.

In the total space $M$ of $\mathcal E$ over $S'$, take $A^*$ to be the zero section over $A'$ and $T^*$ the graph of this section over $T'$. Then
\[
 A^*\cap T^*=W',\quad
 C(M,A^*)\simeq K_A,\quad C(M,A^*\cup T^*)\simeq K_B .
\]
For the first equality the ideal cutting out $W'$ already contains the ideal from $A'$. The map of diagrams given by the bundle projection and the projections off $\mathbf A^1$ induces quasi-isomorphisms at $S,A,T$ by homotopy invariance and is the identity on the two labelled copies of $W_\pm$. The closed-cover exact sequence of sheaves for the union gives the Mayer--Vietoris fibre, functorially before taking cohomology. Thus both identifications respect $K_B\to K_A$. Projection to $S$ identifies both maps to absolute cohomology. The embeddings at $0$ and $1$ keep the copies of $W$ separate even when the original divisors meet. This construction is only needed on the generic fibre.

\subsection{The global maps and the normalization of the trace}

View each of these $K$-schemes as a $\Q$-scheme by composition with $\operatorname{Spec}K\to\operatorname{Spec}\Q$. Denote the resulting scheme by a subscript $0$. Over an algebraic closure this takes the disjoint union over the embeddings of $K$. In cohomology it gives induction. Put
\[
 \begin{split}
 U_A&=H^n(M_0,A^*_0)(m),\qquad
 U_B=H^n(M_0,(A^*\cup T^*)_0)(m),\\
 E&=H^n(S_0)(m),\qquad
 V=\ker\big(L:E\longrightarrow H^{n+2}(S_0)(m+1)\big).
 \end{split}
\]
Here and below cohomology without a coefficient subscript in the comparison argument denotes a system. The objects and maps
\[
                   U_B\longrightarrow U_A\longrightarrow E
                  \longleftarrow V
\]
belong to the same category over $\Q$. Indeed XXIX, Theorem~9.2(i) and Propositions~31.3 and 37.2, cover finite diagrams of closed pairs of separated finite type schemes, with the given Betti, adic and filtered de Rham data. This includes the union, which need not be smooth, and the nonproper $M_0$. The arrow into $E$ uses the inverse of pullback to $M_0$, an isomorphism by homotopy invariance and faithful exact realization. The objects $U_Y$ may be mixed. The smooth projective $S_0$ gives a pure $E$ of weight zero and hence a pure $V$.

Here is a way to check the tensors used with this diagram within XXIX. For objects $D,D'$ there, a rational Betti matrix $f$ that intertwines the Galois actions at one prime is a morphism. In fact XXIX, Theorems~9.2(ii) and 22.3, equation~(22.2), identify the scalar extension of the rational morphism space with this intertwining space in the given coordinates. The class of $f$ in the rational quotient of all Betti matrices by the morphism space vanishes after faithful scalar extension. This argument requires a \emph{rational} Betti matrix to start with.

Apply this observation to the cup products, the ample class and the component algebra $H^0(S_0)$. The ordinary Betti--\'etale comparisons identify their matrices with the geometric operations, which are Galois equivariant. For the corresponding operations on pair diagrams see also \cite[Lemma~2.1 and Proposition~3.1]{ATC16a}. In particular the kernel defining $V$ has the actual primitive realizations. One does not have to identify two abstract categories of realizations to transport these maps.

Write $\delta=\deg_S L^n$. The variety $S$ is geometrically connected by weak Lefschetz. On $S_0$ take the trace
\[
 \Tr_{S_0}=\delta\,\Tr_{H^0(S_0)/\Q}\circ (L^n)^{-1}
                 :H^{2n}(S_0)(n)\longrightarrow\mathbf1 .
\]
Here $L^n$ starts on $H^0(S_0)$, and the algebra trace sums the coordinates after splitting. As in \cite[proof of Proposition~2.3]{ATC16a}, this gives integration on every geometric component followed by summation. We obtain a morphism
\begin{equation}\label{eq:globalQ}
        Q:V\otimes V\longrightarrow\mathbf1,\qquad
        Q(x,y)=(-1)^m\Tr_{S_0}(xy).
\end{equation}
It is symmetric and perfect by Poincar\'e duality and primitive decomposition. In particular $V$ is self-dual by a \emph{specified} arrow. Perfection here precedes taking any fixed vectors.

The classes $w(z)$ from Lemma~\ref{lem:ambientclass} define maps $\mathbf1\to V$. In Betti cohomology take the tuple of the classes over all embeddings. These are restrictions of rational polynomials in Chern classes of the ambient bundles over $K$. Their adic tuples are the cycle classes, by compatibility with first Chern classes and the splitting principle, and are Galois invariant. The same matrix argument gives maps to $E$. Their composites with $L$ vanish at one prime by the lemma, hence vanish in systems. This also gives the map for $\rho=(-1)^m w(h^m)$. The construction of $w(z)$ is only needed for the projection and normalization arguments.

\subsection{Taking fixed vectors before taking images}

For a rational system $D$ over $\Q$ denote the rational space of XXIX, Sections~39.4 and 43, by
\[
   I_p(D)=I_p^0(D)=\Hom_p^{\WD}(\mathbf1,D).
\]
The superscript $0$ denotes descent of the arithmetic kernel, as in XXIX, Lemma~39.5. By Theorems~42.3 and 43.1 there this is defined also for mixed systems. It is natural for global arrows and has product maps $I_p(D)\otimes I_p(D')\to I_p(D\otimes D')$ with the ordinary coefficient realizations. We only need these maps in the indicated direction.

For $\ell\ne p$ we have, over $\Q_\ell$ itself,
\begin{equation}\label{eq:invariants}
 I_p(D)\otimes\Q_\ell
       \simeq \big(\ker N_\ell\big)^{W_p}
       =D_\ell^{G_{\Q_p}} .
\end{equation}
Here $W_p$ is the local Weil group and $N_\ell$ acts on the local realization of $D$. In fact a vector fixed by inertia is killed by $N_\ell$ by taking the logarithm on an open subgroup where inertia acts by $\exp(t_\ell N_\ell)$. On this kernel the Weil action agrees with the original action, and the Weil group is dense in the decomposition group. This uses the actual Weil--Deligne pair of XXIX, Section~43.1. Passing first to a semisimplification of the original representation could change the answer.

\begin{proposition}[Rational comparison]\label{prop:rational}
For the chosen arithmetic, the inclusions $J_{B(z),\ell}\subset J_{A,\ell}$ for any finite list in Theorem~\ref{thm:geom} are obtained from inclusions of rational spaces in a single ambient space. The forms $q_\ell$ are the extensions of a rational form $q$ there. The comparison carries the classes $w(z)$ of Lemma~\ref{lem:ambientclass} and the class $\rho$ of Lemma~\ref{lem:scale} to their prescribed realizations. No signature assertion is needed here.
\end{proposition}

\begin{proof}
For the sign theorem one can choose $K$ with a single place above $p$. Lift a monic irreducible polynomial of the required residue degree over $\F_p$ to a monic integral polynomial. Its reduction is separable and irreducible, so the completion has unramified degree equal to the global degree. At every later enlargement lift in the same way over the preceding local ring. The tower still has a single place over $p$. The lifting procedure in Sections~\ref{sec:ambient} and \ref{sec:second} only requires these residue extensions and choices in Zariski dense sets of lifts.

In general put $F_K=H^0(\operatorname{Spec}K)$. The systems of the pairs over $\Q$ are $F_K$-modules by XXIX, Section~42.4. The indicator $e_v$ of the orbit over $v$ is in $I_p(F_K)$ by XXIX, Lemma~43.2. The product maps followed by the module action give an idempotent on $I_p(D)$ for each of our induced systems $D$. If $v$ is unique this idempotent is the identity. For an induced $D$ with component $D_K$ at the chosen embedding, evaluation there gives
\begin{equation}\label{eq:evaluation}
 e_v I_p(D)\otimes\Q_\ell \ \xrightarrow{\ \sim\ }\
              (D_{K,\ell})^{G_v}.
\end{equation}
Indeed the embeddings in the orbit form a transitive $G_{\Q_p}$-set with stabilizer $G_v$. Translate the value of a fixed vector at the chosen embedding to fill every entry of the tuple, and set the other orbits equal to zero. This is inverse to evaluation and commutes with all the maps of pairs.

In $e_v I_p(E)$ take
\[
 J_Y=\im\big(e_v I_p(U_Y)\longrightarrow e_v I_p(E)\big).
\]
By the pair construction and \eqref{eq:evaluation}, extension gives exactly $J_{Y,\ell}$. This uses images of maps \emph{on} fixed spaces. No exactness of taking fixed vectors is required. The inclusion $J_B\subset J_A$ comes from the arrow between pairs. By Proposition~\ref{prop:full} and faithful extension at one prime, $J_A=e_v I_p(V)$ inside $e_v I_p(E)$. Thus the larger spaces for the whole list coincide over $\Q$, even if the pairs differ.

Write $Q_p^0$ for the rational pairing on $I_p(V)$ obtained by applying the product, \eqref{eq:globalQ} and $I_p(\mathbf1)=\Q$. On the orbit over $v$, equivariance gives the same value at each embedding since the trace has total twist $n$. Its cardinality is $[K_v:\Q_p]$. Consequently
\begin{equation}\label{eq:placeform}
         q=\frac{1}{[K_v:\Q_p]} Q_p^0\big|_{e_v I_p(V)}
\end{equation}
has precisely the realizations $q_\ell$. Finally apply the global class maps to the unit and then apply $e_v$. Their evaluations are the desired local classes, with no degree factor on the vectors.
\end{proof}

\subsection{Agreement of the two rational structures}\label{sec:same}

There is a possible ambiguity in using XIII to determine the signature of \eqref{eq:placeform}. Its invariant columns are constructed for pure objects by a different kernel. A change of basis over each coefficient field would not identify the rational forms of the two pairings.

\begin{lemma}\label{lem:columns}
For a rational pure system $D$ of weight zero on this arithmetic, the space $I^{\rm XIII}(D)$ of arithmetic columns in XIII, Section~78, equals $I_p(D)$ as a space of tuples in the actual coefficient realizations. In particular there is a natural isomorphism
\begin{equation}\label{eq:kappa}
 \kappa_D:I_p(D)\otimes\C\xrightarrow{\ \sim\ }
 H(D)=(D_{\rm B}\otimes\C)^{K_p^{\rm cpt}},
\end{equation}
where $K_p^{\rm cpt}$ is the closed subgroup of XIII, Section~77. The isomorphism carries products and the unit to their Betti counterparts. For $D=V$ it carries $Q_p^0$ to the restriction of $Q_{\rm B}$.
\end{lemma}
\begin{proof}
XXIX, Lemma~21.4, Theorem~23.1, Lemma~23.2 and the paragraph following its proof, place the pure comparisons of XIII on this same arithmetic, including simultaneous projectors. The geometry has these models by XXIX, Proposition~31.3. We keep the same prolongation over $p$ and the same coefficient identifications. At $\ell\ne p$ the coefficient space in XIII is \eqref{eq:invariants}. At the diagonal it is $D_{\rm cris}(D_p)^{\varphi=1}$ with no filtration condition.

Here is the inclusion of rational spaces. In XIII, Propositions~77.2 and 77.5 and Theorem~78.1, a rational column is represented by an arithmetic arrow from the nominal scalar object into the kernel on six bands. Its components insert the transported vector on the restricted scalar input, including the crystalline period on the diagonal. The bands may be taken arbitrarily long. Use a common cutoff for the effective twist and its inverse Tate factors at each vertex. The weight-zero paragraph of the proof of XXIX, Theorem~41.1, uses these very insertions for the finite detecting prefixes of Proposition~39.6 there. In the boundary convention of that paragraph it puts the negative column at the puncture $p$ and zero at the other punctures. Here $p$ labels the puncture for \emph{all} coefficient primes. Thus this is one overall minus sign on the tuple. Available columns are closed under rational linear combinations, so the original columns are available as well.

By descent and uniqueness in XXIX, Lemma~39.5 and Theorem~41.1, an available column is in $I_p(D)$, with precisely its given coordinates. Indeed the resulting arrow between descended objects is ordinary at a coefficient prime and so is rational on their index spaces by Lemma~39.5. This proves inclusion on a rational basis of $I^{\rm XIII}(D)$. Projection at one $\ell\ne p$ identifies the extensions of both spaces with the full fixed space by XIII, Theorem~78.1 and \eqref{eq:invariants}. They therefore have the same dimension, giving equality. Now XIII, Theorems~78.1 and 79.1 give \eqref{eq:kappa} with products, unit and naturality. These products agree with those of XXIX because they agree on the actual tuples. Apply naturality to the global arrow \eqref{eq:globalQ}.
\end{proof}

\subsection{Consequences independent of the real comparison}\label{sec:ss}
Proposition~\ref{prop:rational} gives the hypotheses of Proposition~\ref{prop:triangular}, without a real comparison. For Theorem~\ref{thm:relations} one also needs nondegeneracy on $J_{A,\ell}$ in Lemma~\ref{lem:fixed}. For this it is enough to use the perfect evaluation pairing of \cite[Lemma~77.1]{ATC13} for the pure weight-zero system $V$ of Proposition~\ref{prop:rational}. The signed trace identifies $V$ with its dual equivariantly. Perfect evaluation on invariants therefore makes the trace nondegenerate on the full fixed space. Distinct place summands are orthogonal, as their embedding supports are disjoint. Thus the form on the $v$-summand, divided by $[K_v:\Q_p]$, is nondegenerate on $J_{A,\ell}$ by Proposition~\ref{prop:full}. Under the rational comparison it suffices to check this at a single coefficient prime for each diagram, since the Gram determinant is rational. No sign or general semisimplicity assertion is needed for this deduction.

There is a further conclusion for the choice of Lemma~\ref{lem:ambientclass}. All the specified functionals descend with their actual scale by Corollary~\ref{cor:actual}. If $z$ is primitive at one prime, it is primitive at all primes by the vanishing test applied to $hz$ on $X$. Its embedded classes $\nu_\ell(z_\ell)$ then come from a single rational vector in $J_A$. Indeed $q_\ell$ on $J_{A,\ell}$ is nondegenerate by Lemma~\ref{lem:fixed}. Its pairing with this vector must be $(-1)^m f_{z,\ell}$ by \eqref{eq:trace}. The rational linear system prescribing the vector has a unique solution. Positivity of the rational form does not enter this argument.

For comparison with \cite{Hen}, apply also \cite[Proposition~3.1]{ATC13} on the actual local Weil modules of the smooth projective complete intersections $S$ in Section~\ref{sec:ambient}. This gives a short route to Frobenius semisimplicity over finite fields in all degrees. The inertia invariants are the finite-inertia fixed part of the kernel of monodromy, hence a Weil-stable subspace on which the action factors through Frobenius. Semisimplicity passes to that subspace. For primitive even middle cohomology use $\nu_\ell$. For $0<i\le\dim X$ cut down to dimension $i$ to embed $P^i(X)$ into primitive middle cohomology, as in the proof of Theorem~\ref{thm:sign}. For $i$ odd, tensor the latter with $H^1$ of an elliptic curve. Both summands of the product polarization annihilate the tensor, so it lies in primitive even middle cohomology. Over a splitting field restrict to an eigenline of Frobenius on $H^1$ to recover a nonzero scalar multiple of the original operator. Degree zero is immediate, and the other degrees follow by hard Lefschetz and primitive decomposition. A nonzero eigenvalue retains its Jordan block sizes under taking a positive power in characteristic zero, so finite extensions do not affect this conclusion. This is an alternative deduction of a result addressed in \cite{Hen}.

\section{The real form of the invariant columns}\label{sec:real}

We determine the real structure carried by the particular comparison \eqref{eq:kappa}. This is necessary even if one knows that a pure system admits a polarization. On a complex line with the form $xy$ the real lines $\Ra$ and $i\Ra$ have opposite signs. We must identify the real form for the actual trace \eqref{eq:globalQ}.

\subsection{The two conjugations}\label{sec:precise}

Write $U=V_{\rm B}\otimes\C$, and write $\sigma x=\bar x$ for conjugation of the scalars in a rational Betti basis. The involution $c_V$ induced by Galois complex conjugation is \emph{linear}. In particular on a variety viewed over $\Q$ it can interchange components. Put
\[
                  C_V=h_V(i),\qquad J_V=C_V\sigma ,
\]
where $h_V(z)$ acts on type $(a,a')$ by $z^a\bar z^{a'}$. In weight zero $C_V$ is real and $C_V^2=1$, hence $J_V^2=1$.

\begin{lemma}[Real structure of the comparison]\label{lem:conj}
For the induced primitive system $V$ of \eqref{eq:globalQ} the column comparison of Lemma~\ref{lem:columns} satisfies
\begin{equation}\label{eq:conj}
               \kappa_V(\bar a)=J_V\kappa_V(a)
                     \qquad(a\in I_p(V)\otimes\C).
\end{equation}
On the left conjugation is defined by the rational space $I_p(V)$. In particular $\kappa_V(I_p(V)\otimes\Ra)=H(V)\cap U^{J_V=1}$.
\end{lemma}
\begin{proof}
We use the presentations in XIII, Sections~57--58, 62 and 74--79, on the common arithmetic of Section~\ref{sec:same}. We recall the parts of the construction on which conjugation acts. A pin restricts sections at a place to a specified duration. The bands used for the local kernel are the finite intervals of orders at the puncture $p$ in XIII, Section~77. We work in the \emph{archimedean realization} of these arithmetic objects, including when the puncture is finite. A Betti reading is the conversion on a pin at infinity that replaces a coefficient by copies of a scalar object indexed by its Betti lattice. All conjugated maps below have conjugate source and target, identified with the original ones only on factors with a specified real structure.

\medskip\noindent\textit{1. The coefficient and its Hodge indices.}
We may omit $V=0$. Take a sufficiently large positive even $b$ and put $P=V(b)$. The bounded indices and effective twists in XXIX, Section~22, Theorem~23.1 and Proposition~31.3, give an effective presentation. Both signs and further effective twists are available by XIII, Theorem~72.3 and its proof under \emph{Signs}. XIII, Lemma~76.3, identifies the resulting finite-pin comparisons at common cutoff for different effective twists. Throughout we take the full rational coefficient before any splitting over $\C$.

Use XIII, Theorem~75.4, for the centered compact action $R_V$ in the fixed Betti coordinates. The centered Tate action is trivial. The summands $P_{u,v}$ in XIII, Proposition~80.5, have $u+v=2b$ and Hodge type $(-u,-v)$. These are the summands for the \emph{geometric} Hodge structure. Indeed XXIX, Theorem~24.1 and the end of Section~24.1, identify the cutoff filtration on a pure grade with the filtration of XIII, Proposition~80.5, in the Gaussian orientation. XXIX, Proposition~37.2, identifies the filtration and periods for our pairs, and strictness gives the assertion on the primitive kernel. In particular $\sigma$ exchanges $P_{u,v}$ and $P_{v,u}$. On the corresponding subspace of $U$ the type is $(b-u,b-v)$ and
\begin{equation}\label{eq:cvindices}
         C_V=i^{v-u}=(-1)^{v-b}=(-1)^v.
\end{equation}
The last equality uses even $b$. The sign is unchanged on interchanging the two indices.

We record a choice of basis that matters in untwisting. In XIII, Section~61, the row vectors are $e_\pm=(1\mp iI)e/2$ where the rational CM homology vector $e$ is fixed by the linear involution, and the integral CM operator $I$ satisfies $I^2=-1$. Scalar conjugation exchanges $e_+$ and $e_-$. The ordered wedge $e_+\wedge e_-$ used for Tate cancellation in XIII, Lemma~63.2, changes sign. Its $b$-th power and the dual power are therefore real. Passing from a rational Tate basis to these powers changes the two identifications by reciprocal real factors. Thus we can identify the underlying complex indices of $P$ and $V$ without changing scalar conjugation.

\medskip\noindent\textit{2. Which maps are real.}
The real realization of a rational arithmetic arrow is a map of real spaces, with strict exactness as in \cite[Theorem~7.8]{SAC2}. There are three applications here.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The section diagrams, restrictions and scalar increases are defined before complexification by XIII, Theorem~72.3(ii)--(iii), and XXIX, Theorem~22.3 and Proposition~22.7. For a rational word their complexifications commute with scalar conjugation. This applies to the nominal scalar restrictions of XIII, Proposition~77.2. A simultaneous rational projector is real as well, since clearing its denominator gives an integral intertwiner at common cutoff.

\item The Betti operation itself is integral and retains the coefficient lattice, or its dual, as the multiplicity space \cite[Definitions~7.12(4) and 24.1, Theorem~24.2(3)]{SAC3}. XXIX, Proposition~22.7, gives these operations on the models just chosen. At the vertices use the common positive cutoff $c$ of XIII, Section~77. For each fixed wide twist take the finite duration $s$ needed to detect the target. Then $s/c$ is constant in the auxiliary parameter, so both directions are available, also for a word with inverse Tate letters. Where the restriction is constructed by a quotient of wide sections, the real maps on the presentation descend to real maps on the quotient. In the lattice basis conjugation on the coefficient is $\sigma$. Quadratic color changes use a power of the real matrix of the linear involution \cite[Definition~33.7 and Proposition~33.8]{SAC3}. In particular the $c_V\sigma$-fixed real form used in the de Rham packing in XXIX, Section~24.1, does not replace the lattice in this operation.

\item Scalar sector projections are real. In the proof of XIII, Proposition~57.5(2), each cell projector is integral, obtained from the two complementary increases at a cut. For a step matrix $\sum E_\alpha A_\alpha$, with $E_\alpha$ these scalar projectors, conjugation gives $\sum E_\alpha\bar A_\alpha$ on real indices. The same identity holds for the cost limits used for the continuous sector matrices in XIII, Propositions~62.2 and 77.5. Indeed on a complexified real presentation conjugation acts by $(x,y)\mapsto(x,-y)$ on the two coordinates. Composition on either side by this fixed real map preserves cost convergence, whose limit is unique \cite[Definition~55.1 and the discussion following it]{SAC2}. On disjoint supports this calculation persists by XIII, Proposition~57.5(2). For a complex summand represented by an idempotent the conjugated calculation uses the conjugate idempotent.
\end{enumerate}
In particular the last assertion gives conjugation of matrix \emph{entries} with the sector labels fixed. No reality of the compact matrices or of the two complex comparison maps has been assumed.

\medskip\noindent\textit{3. The auxiliary state and the sign.}
Write $L_{2b}=L_1^{\otimes 2b}$ for the ordered auxiliary factor in XIII, Proposition~62.1. It is invertible for the external product on disjoint supports. Its normalized rank is one in that construction, and it must not be treated as a one-dimensional complex vector space. The row $\ell_{u,v}$ consumes this factor. The conjugation law of XIII, Proposition~62.1(iv), equation~(62.4), is
\[
 \overline{\ell_{u,v}}=(-1)^v\ell_{v,u}(1\boxtimes J_L^{\otimes 2b}),
 \qquad J_L:\overline{L_1}\longrightarrow L_1,\qquad J_L\overline{J_L}=-1 .
\]
Set $D_b=(-1)^b J_L^{\otimes 2b}:\overline{L_{2b}}\to L_{2b}$. Then
$D_b\overline{D_b}=1$ and $\overline{\ell_{b,b}}=\ell_{b,b}(1\boxtimes D_b)$. Keep the same ordered copies in every row. If $\pi_{u,v}$ is the Betti projection onto $P_{u,v}$, write $\Delta=\sum_{u,v}\ell_{u,v}\pi_{u,v}$, suppressing identities on scalar factors. Since $\bar\pi_{u,v}=\pi_{v,u}$, we obtain
\begin{equation}\label{eq:block}
                    \bar\Delta=\Delta(C_V\boxtimes D_b).
\end{equation}
Indeed after swapping the labels, the coefficient left on block $(u,v)$ is $(-1)^{u-b}=(-1)^{v-b}$. This calculation compares the diagonal row to the balanced one on precisely the same state.

\medskip\noindent\textit{4. Commutation on the given Betti space.}
We give the argument of the first paragraph of XXIX, proof of Lemma~150.2, in this self-dual case. We need commutation in the given coordinates, which is stronger than the existence of an invariant polarization. Put $R=R_P$ on the centered compact group and define
\[
                     R^\#(d)=C_V\overline{R(d)}C_V^{-1}.
\]
We check admissibility in XIII, Definition~75.1.

First, $R$ preserves the perfect form $Q_{\rm B}$ under the chosen twist identification, by XIII, Theorem~75.4 and triviality of the centered Tate character. Thus $R\simeq R^\vee$. An invariant positive Hermitian metric, obtained by compact averaging, identifies $\bar R$ with $R^\vee$. Hence $R^\#$ is in the prescribed centered class. This step uses no sign of the rational local form. On the circle, conjugating the character and exchanging the two spaces gives the original action, since the exponents $u-v$ and $v-u$ are opposite. For the real Weil lift, XIII, Proposition~80.5, gives $R(j)x=(-1)^v c_P x$ for $x\in P_{u,v}$. The matrix $c_P$ is real and exchanges the indices. Their parities agree, so the rule for the involution is unchanged.

For the remaining test let $a_y$ be the time-zero representative of an absolute label at the negative axis $y$ in XIII, Proposition~62.2. In the notation of XIII, equation~(74.2) and Definition~75.1, put
\[
        \ell_{R,y}=\Delta R(a_y)^{-1},\qquad
        Q_{R,r}=\res_y\ell_{R,y}
\]
on principal parts of duration $r$. Here the residue is on the scalar factor. It is real, being the connecting operation on the scalar restriction diagram. In a different quadratic chart the output is multiplied sectorwise by a power of $c_P$, also real. By step 2(c) the matrix is conjugated at the same label. Since $R$ and $R^\#$ have the same circle spaces, \eqref{eq:block} and the definition of $R^\#$ give
\begin{equation}\label{eq:probeconj}
       \overline{Q_{R,r}}=Q_{R^\#,r}(C_V\boxtimes D_b).
\end{equation}
In this identity one uses $C_V\overline{R(a_y)^{-1}}=R^\#(a_y)^{-1}C_V$. It does not yet use commutation of $J_V$ with $R$.

Write $P_{P,s}$ for the arithmetic probe and $t_j^+$ for the scalar transfers in that test. Both are real on the full rational coefficient, by XIII, Proposition~58.1(ii)--(iii). For (iii), short prefix extensions are supplied by the integral section models. Lift a short prefix through split restriction at a sufficiently small cutoff, read forward to the requested duration and increase the cutoff. This is the short-extension construction in the proof of XIII, Theorem~72.3, using \cite[Theorem~24.2(3)]{SAC3}. It applies on the prescribed supports by XXIX, Lemmas~21.4 and 23.2. The transfers act trivially on the coefficient index and the state. Use the reference width and durations of XIII, Definition~75.1. The cutoff for this test is separate from that used on the finite bands below. Equation~\eqref{eq:probeconj} at $r$ and $r_j$ yields
\[
 \overline{P_{P,s}Q_{R,r}-Q_{R,r_j}t_j^+}
     =\big(P_{P,s}Q_{R^\#,r}-Q_{R^\#,r_j}t_j^+\big)
                         (C_V\boxtimes D_b).
\]
The source change is the same at both durations. Neither conjugation nor an isomorphism of the source changes the rank of the image. The rank on the left tends to zero by admissibility of $R$, so $R^\#$ passes the test. Uniqueness in XIII, Lemma~75.2, now gives $R^\#=R$. Removing the centered Tate twist gives
\begin{equation}\label{eq:compactreal}
                 J_V R_V(d)=R_V(d)J_V .
\end{equation}
All time factors omitted by centering are real. In particular $H(V)$ is $J_V$-stable. The argument gives no invariance of individual Hodge spaces under arbitrary $R_V(d)$, and we shall not use such invariance.

\medskip\noindent\textit{5. From the two forward maps to the finite band.}
At a vertex $i$ let $A_i=P_i(c)T_i(c)^{-b}$ be the word presenting $V$, with $T=\mathbf1(1)$. The symbol $A_i$ here denotes a coefficient word, independent of the divisor $A$. Let $\mathbf1_i$ denote the scalar word. By XIII, Lemma~76.1, there are two forward maps at unchanged twist
\begin{equation}\label{eq:span}
 A_i\boxtimes L_{2b}\xrightarrow{\ u_i\ } P_i(c)
 \xleftarrow{\ \GG_i\ }(U\otimes\mathbf1_i)\boxtimes L_{2b}.
\end{equation}
They respect restriction. On a pin at infinity the first reads as the balanced row $\ell_{b,b}$ on each index after Betti conversion of the word. The second reads as $\Delta R_P(a_i)^{-1}$ in the Gaussian chart by XIII, Proposition~74.2. By steps 2 and 3 the first reading conjugates by precomposition with $1\boxtimes D_b$. In particular the conversion of the inverse Tate letters precedes the balanced row, so their lattice coordinates contribute no further sign. By \eqref{eq:block} and \eqref{eq:compactreal} the second satisfies
\[
 \overline{\Delta R_P(a_i)^{-1}}
   =\Delta(C_V\boxtimes D_b)\overline{R_P(a_i)^{-1}}
   =\Delta R_P(a_i)^{-1}(C_V\boxtimes D_b).
\]
The matrix need not be block diagonal. The commutation proved in step 4 is what moves $C_V$ to the source.

We explain the passage from these readings to equalities of maps, using the construction in XIII, proof of Lemma~78.4, \emph{Real coordinates}. Fix a vertex band $[0,D)$ as in XIII, Proposition~77.2. Keep the other axes as disjoint spectators. Widen at infinity, away from $p$. Write $\lambda$ for the width removed by the finite band, and $h$ for an upper bound on the unary width costs of the three words in \eqref{eq:span}, also allowing intermediate Betti conversions. All are finite at the chosen cutoff. Choose the new width $d$ and then a uniform pin of duration $s$ at infinity with
\[
                        d-\lambda>h,\qquad s>d+h.
\]
These inequalities serve different purposes. By the upper inertia bound the lower twist after removal of the finite band has vanishing $H^1$, so restriction from wide sections to the band is onto for both sources. By the lower inertia bound the target twist after removal of the infinity pin has vanishing $H^0$, so restriction of the target to that pin is injective. These are the one-axis tests of \cite[Definitions~7.10--7.12 and \S7.4]{SAC3}, supplied for the words by XIII, Theorem~72.3. The regular quotient and disjoint increase rules give the same band at the original twist. A pin used for Betti conversion can itself be presented at wide vertices by increasing away from that pin. This leaves the pin unchanged. Thus step 2(b) applies even though the detecting restriction has a negative residual width. All these operations allow the disjoint factors in \eqref{eq:span}.

Let $F$ be either forward map and $S_F$ the source change just computed. Denote the detecting restriction followed by target Betti conversion by $B_\infty$. It is real and injective. On the conjugate wide source we have
\[
                 B_\infty\bar F=\overline{B_\infty F}
                               = B_\infty F S_F.
\]
This proves equality on wide sections. For clarity let $r_{\rm in},r_{\rm out}$ be the finite restrictions with the disjoint increase undone. The first acts trivially on the state and commutes with the fixed index change, hence $S_F\bar r_{\rm in}=r_{\rm in}S_F$ with the appropriate widths. Writing $F_D$ for the band map, naturality gives
\[
 \bar F_D\bar r_{\rm in}
  =r_{\rm out}\bar F=r_{\rm out}F S_F
  =F_D S_F\bar r_{\rm in}.
\]
The conjugate source restriction is onto. Thus, suppressing the band subscript, we have proved
\begin{equation}\label{eq:graphs}
         \bar u_i=u_i(1\boxtimes D_b),\qquad
         \overline{\GG_i}=\GG_i(C_V\boxtimes D_b)
\end{equation}
on the entire band. Merely knowing that the graphs are standard in the sense of XIII would not give these identities.

On these uniform finite pins both inverses in \eqref{eq:span} exist at unchanged twist by XIII, Lemma~76.1 and the proof of Proposition~77.5. We never invert on unmarked wide sections. Let $g_i$ be the map of that lemma determined by $u_i(g_i\boxtimes1)=\GG_i$. Conjugating and using \eqref{eq:graphs} on the two sides yields
\[
            u_i(\bar g_i\boxtimes D_b)
             =u_i\big((g_i(C_V\otimes1))\boxtimes D_b\big).
\]
Cancel the injective $u_i$ and the isomorphism $D_b$, then adjoin the inverse state and use the ordered evaluation. We obtain
\begin{equation}\label{eq:gauge}
                         \bar g_i=g_i(C_V\otimes1).
\end{equation}
Only the forward maps were compared by detection. This argument takes no limit of inverses, and all durations were fixed before using inverse Betti conversion.

\medskip\noindent\textit{6. The real structure on arithmetic columns.}
In XIII, Proposition~77.5, equation~(77.5), the insertion is an isomorphism from the nominal scalar object complexified at infinity, with multiplicity $H(V)$, onto the complexified kernel on sufficiently long bands. Its formula is
\[
 \mathcal I(s,x)=\big(g_i M_i(R_i s\otimes x)\big)_i,\qquad
                 M(dK_p^{\rm cpt})=R_V(d)|_{H(V)} .
\]
Here $R_i$ is nominal scalar restriction and $M_i$ denotes sector multiplication by the indicated matrix. On each cell \eqref{eq:compactreal} gives
$C_V\overline{R_V(d)x}=R_V(d)J_Vx$. Apply \eqref{eq:gauge} and pass to the limits of step matrices as in step 2(c). On all six vertices this gives
\begin{equation}\label{eq:insertreal}
                    \overline{\mathcal I(s,x)}=\mathcal I(\bar s,J_Vx).
\end{equation}
There is no choice of a conjugation on the unknown column space in this computation.

For $a\in I_p(V)$, Lemma~\ref{lem:columns} and XIII, Theorem~78.1, identify $s\mapsto\mathcal I(s,\kappa_V(a))$ with the complexification of the real realization of the arithmetic arrow representing $a$. Its conjugate value at $s$ is therefore $\mathcal I(\bar s,\kappa_V(a))$. By \eqref{eq:insertreal} and uniqueness of the constant column in that theorem, $J_V\kappa_V(a)=\kappa_V(a)$. Extending this equality antilinearly proves \eqref{eq:conj}. Bijectivity of \eqref{eq:kappa} gives the equality of real spaces.
\end{proof}

\subsection{Positivity and the sign of an intersection}

\begin{proposition}[Positivity on the rational local space]\label{prop:sign}
For the diagrams of Theorem~\ref{thm:geom}, the rational form $q$ in \eqref{eq:placeform} is positive definite on $J_A$. In particular Condition~\ref{cond:det} holds. With the choices of Lemma~\ref{lem:ambientclass} both tests in Proposition~\ref{prop:oneprime} hold.
\end{proposition}
\begin{proof}
Applying the middle Hodge--Riemann bilinear relations \cite[Remark~3.1.1 and Theorem~3.1.2(c)]{dCM} at each embedding and summing gives
\[
                 Q_{\rm B}(x,C_V\bar x)>0\qquad(0\ne x\in U).
\]
Indeed in degree $2m$ the sign $(-1)^{(2m)(2m-1)/2}$ is $(-1)^m$. For the convention for $B_i(x,Cy)$ and compatibility with twisting see also the proof of \cite[Proposition~2.3]{ATC16a}. The twist by $m$ preserves the difference of the Hodge indices, which is even. Moving the Weil operator to the conjugate argument thus gives the same factor. For a rational Betti generator $t$ of the Tate line, the two factors $t^m$ on the inputs are paired using the same $t^{2m}$ in the trace. There is no additional period sign.

Let $0\ne a\in I_p(V)\otimes\Ra$ and $x=\kappa_V(a)$. Lemma~\ref{lem:columns} identifies the forms, and Lemma~\ref{lem:conj} gives $x=C_V\bar x$. Consequently
\[
                Q_p^0(a,a)=Q_{\rm B}(x,x)=Q_{\rm B}(x,C_V\bar x)>0 .
\]
Restrict to the rational place summand and divide by $[K_v:\Q_p]>0$. By Proposition~\ref{prop:rational} this gives the claimed positivity on $J_A$ and hence on every $J_{B(z)}$. Extension of scalars preserves dimensions. The Gram determinants in rational bases give positive rational representatives $d_Y$, including $1$ for a zero space.

The same proposition gives the specified rational vector $w(z)$, proving test (i). For (ii) extend the comparison at $\ell$ to $\C$ by a field embedding and use $\kappa_V$ on the place summand. The pullback of $Q_{\rm B}$ is $[K_v:\Q_p]q$. By \eqref{eq:conj} the image of $w(z)$ is fixed by $J_V$ and the complex image of the rational subspace $J_{B(z)}$ is stable under $J_V$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:sign}]
Proposition~\ref{prop:sign} verifies Condition~\ref{cond:det} for every diagram required in Section~\ref{sec:detargument}. This proves the theorem by the determinant argument there.

One can also read the sign directly at the specified prime. In the middle dimension over $\ol{\F}_p$, take the diagram of Lemma~\ref{lem:ambientclass} for a cycle $z$ with nonzero primitive class at $\ell$. Let $u$ be the orthogonal projection of the rational vector $w(z)$ onto $J_{B(z)}^\perp$ inside $J_A$. The projection exists over $\Q$ by Proposition~\ref{prop:sign}. Equation~\eqref{eq:project} gives $u\otimes 1=\nu_\ell(z_\ell)$, so $u\ne0$. The isometry of Theorem~\ref{thm:geom} gives an equality of rational numbers, since it gives equality in $\Q_\ell$,
\[
                      (-1)^m\deg(z^2)=q(u,u)>0.
\]
The complete intersection and specialization arguments of Section~\ref{sec:detargument} apply at this same prime. Neither route requires that the local invariant columns be of Hodge type $(0,0)$.
\end{proof}

\section{Consequences and limits}\label{sec:num}

\subsection{The rational space of primitive algebraic classes}
Fix a polarization and a coefficient prime. By Theorem~\ref{thm:sign}, the signed form on the rational space of cohomologically primitive algebraic classes is positive definite also after scalar extension to $\Ra$. Indeed for any finite rationally independent list the Gram matrix is rational. Positivity on rational vectors implies real semidefiniteness by density. A singular rational matrix would have a nonzero rational null vector, so the matrix is positive definite. In particular the list is also independent in $\ell$-adic cohomology, bounding its size by a Betti number. This argument concerns the algebraic subspace.

\subsection{Numerical primitivity in codimension two}
For the next consequence there is a separate input about one-cycles. OpenAI \cite[Corollary~14.1]{Div} states the rational Tate surjectivity for divisors and, in the projective case, for one-cycles over finitely generated fields of positive characteristic. Pham \cite[Theorem~1.4(a)]{Pham} deduces the coincidence of numerical and homological equivalence for one-cycles over arbitrary fields of positive characteristic under his stated inputs. This includes all codimensions in dimension at most three, using the classical divisor theorem of Matsusaka \cite{Matsusaka}. See also \cite{Pham2} for results under additional support or coniveau hypotheses. We recall where this separate divisor result enters the one-cycle argument.

\Needspace{8\baselineskip}
\begin{corollary}\label{cor:two}
Let $X$ be a smooth projective $d$-fold over an algebraically closed field of characteristic $p$ and $\ell\ne p$. Numerical and $\ell$-adic homological equivalence coincide on rational codimension-two cycles. For $d\ge4$ and an ample class $h$ the pairing $\deg(z^2 h^{d-4})$ is strictly positive on nonzero rational numerical classes with $h^{d-3}z=0$ numerically.
\end{corollary}
\begin{proof}
We first deduce the needed one-cycle statement from \cite[Corollary~14.1]{Div}. Let $w$ be a rational one-cycle numerically equivalent to zero. Descend $X,h,w$ to a finitely generated field of definition. By hard Lefschetz the inverse image of its class by
\[
 h^{d-2}:H^2(X,\Q_\ell(1))\longrightarrow H^{2d-2}(X,\Q_\ell(d-1))
\]
is invariant under the Galois group of this field, for $d\ge2$. By the divisor input this inverse image is a $\Q_\ell$-linear combination of divisor classes. Its intersection against every divisor with $h^{d-2}$ is zero. The Hodge index theorem for divisors gives a nondegenerate pairing on the rational N\'eron--Severi space, also after scalar extension. Indeed one can cut by sufficiently high multiples of $h$ down to a smooth surface. Restriction of divisor classes is injective by weak Lefschetz in degree two and the Kummer sequence. The restricted subspace contains an ample class, so the surface index theorem gives the claim. The inverse image therefore vanishes. This argument does not assume that a numerically trivial cycle stays numerically trivial on an arbitrary closed specialization.

This proves the required implication for one-cycles. For a numerically primitive codimension-two cycle $z$ as in the statement apply this to $w=h^{d-3}z$. Its cohomology class vanishes. Theorem~\ref{thm:sign} now gives strict positivity if the class of $z$ is nonzero. If $z$ itself is numerically trivial, the same argument applies and the intersection number is zero, forcing its class to vanish. The converse follows from compatibility with intersection products. In dimension three the one-cycle argument already suffices. Dimensions at most two are immediate.
\end{proof}

\begin{remark}
In higher codimension the same method would require control of numerically trivial cycles of dimension $r-1$ in order to apply Theorem~\ref{thm:sign} to a numerically primitive codimension-$r$ class. On a fourfold the corollary and its one-cycle input give equality of numerical and homological equivalence in all codimensions, using also the divisor and degree cases. In higher dimension the result for codimension two need not address cycles of dimension two. In particular it gives no induction proving all of standard conjecture D.
\end{remark}

No conclusion here identifies all Tate classes with algebraic classes. The argument uses $\ell\ne p$ throughout. In particular it does not give a comparison of crystalline cycle classes with the other realizations, and it does not prove the Lefschetz standard conjecture.

\clearpage
\begingroup\small
\bibliohead

\endgroup

\begin{thebibliography}{99}
\bibitem{Segre}
F. Alderliefste (coordinator), The Lefschetz standard conjecture is equivalent to critical surjectivity on algebraic classes of the Segre square, \linkhx{2612.04457v2}. The title page credits Gemini 4 Neon and GPT-6.3 Astra.
\end{thebibliography}
\end{document}